%% file: coulomb-riesz-3d-sharp-constant.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Sharp constants for Riesz means of the three-dimensional Coulomb Hamiltonian below the critical exponent},pdfauthor={Yan Ru Pei},pdfkeywords={Lieb-Thirring inequality, Riesz means, Coulomb Hamiltonian, semiclassical bound, sharp constant, Riemann sums, Abel-Plana formula, Hurwitz zeta function, interval arithmetic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cT}{\mathcal T}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Sharp constants for Riesz means of the three-dimensional\\Coulomb Hamiltonian below the critical exponent}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026\quad(version~4)\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25026027}{\texttt{doi:10.5281/zenodo.25026027}}}
\begin{document}
\maketitle
\begin{abstract}
For the three-dimensional Coulomb Hamiltonian, let \(L(\gamma)\) be the sharp constant in the comparison of the Riesz mean of order \(\gamma\) with its semiclassical phase-space integral. Frank, Helffer and Nicoleau proved that \(L(\gamma)>1\) for \(0<\gamma<2/3\) and observed numerically that more energy levels determine the optimum as \(\gamma\) increases. We classify the optimal number of distinct energies below the cutoff throughout this interval. The trace includes their multiplicities. Every positive integer \(N\) is the unique winning count on an open interval of exponents. At the transition \(\gamma_N\) exactly \(N\) and \(N+1\) tie, their window constants cross transversely, and each has a unique maximising scale. The spacings satisfy \(\gamma_{N+1}-\gamma_N\sim c/[3N(\log N)^2]\), with \(c=0.3576419105\ldots\) given by a Hurwitz zeta maximum.

The first two transitions lie in \([0.602780,0.602782)\) and \([0.613350,0.613360)\). Interval bounds on the logarithms of the window maxima enclose the successive crossings through the transition from 497 to 498 levels. A phase-resolved Abel--Plana formula controls all remaining windows and the derivatives that determine which window wins. The two arguments meet at \(\gamma=13/20\), where precisely 498 levels are optimal.
\end{abstract}

\section{Introduction and main result}\label{sec:intro}

For \(h,\kappa,\mu>0\) and \(0<\gamma<3/2\) we compare the Riesz mean \(\Tr(-h^2\Delta-\kappa|x|^{-1}+\mu)_-^\gamma\) of the Coulomb Hamiltonian in \(L^2(\R^3)\), where \(t_-=\max\{0,-t\}\), with the phase-space integral
\[
\Phi_\gamma(h,\kappa,\mu):=\iint_{\R^3\times\R^3}\bigl(h^2|\xi|^2-\kappa|x|^{-1}+\mu\bigr)_-^\gamma\,\frac{\dd x\dd\xi}{(2\pi)^3},
\]
which is finite precisely for \(\gamma<3/2\) \cite[p.~1]{FHN}. Let \(L(\gamma)\) be the smallest constant such that
\begin{equation}\label{eq:main-ineq}
\Tr(-h^2\Delta-\kappa|x|^{-1}+\mu)_-^\gamma\le L(\gamma)\,\Phi_\gamma(h,\kappa,\mu)\qquad\text{for all }h,\kappa,\mu>0 .
\end{equation}

Frank, Helffer and Nicoleau \cite{FHN} ask whether the Riesz means ``can be bounded by the corresponding semiclassical phase space integral'' \cite[abstract, p.~1]{FHN}, that is, whether \(L(\gamma)=1\). In three dimensions they prove \cite[Theorem~1, p.~2]{FHN} that the bound with constant one holds, with strict inequality, for \(2/3\le\gamma<3/2\), and that it fails for every \(0<\gamma<2/3\). By the semiclassical limit, \(L(\gamma)=1\) for \(2/3\le\gamma<3/2\) and \(L(\gamma)>1\) for \(0<\gamma<2/3\). In two dimensions their Theorem~2 \cite[p.~2]{FHN} identifies the sharp constant for every \(\gamma\): it is the larger of one and the best constant for the lowest eigenvalue alone. (In dimensions \(d\ge4\) the bound with constant one holds for \(1\le\gamma<d/2\) \cite{CCWZ}, and by \cite[p.~1]{FHN} it fails there for \(0<\gamma<1\). The growth of the optimal level count as \(\gamma\uparrow1\) in these dimensions is studied separately in \cite{PeiHighD}.) For three dimensions they report numerics instead \cite[pp.~3--4, end of \S1]{FHN}: the sharp constant appears to be ``determined by the lowest energy level up to \(\gamma_1\approx0.6028\)'' \cite[p.~3]{FHN}, then ``by the two lowest energy levels up to \(\gamma_2\approx0.6134\)'' \cite[p.~4]{FHN}, and so on, with a number of levels that seems to diverge as \(\gamma\uparrow2/3\). They add: ``We do not pursue this question further in this paper'' \cite[p.~4]{FHN}. We determine the first two regimes and their thresholds (Theorem~\ref{thm:main}), the growth of the optimal level count (Theorem~\ref{thm:rate}), and the order of all transitions (Theorem~\ref{thm:all-windows}), including their asymptotic spacing (Theorem~\ref{thm:stairs}).

\paragraph{Levels.} The negative eigenvalues of \(-h^2\Delta-\kappa|x|^{-1}\) are \(-\kappa^2/(4h^2n^2)\), \(n\ge1\), with multiplicity \(n^2\) (see \cite[\S2.5, p.~6]{FHN}). Put
\[
t:=h^2\mu/\kappa^2 .
\]
Exactly the \(N\) lowest levels lie below \(-\mu\) if and only if \(t\in\cT_N:=[\,1/(4(N+1)^2),\,1/(4N^2))\); thus \(\cT_1=[1/16,1/4)\), \(\cT_2=[1/36,1/16)\), \(\cT_3=[1/64,1/36)\). By scaling, the ratio of the two sides of \eqref{eq:main-ineq} depends only on \(\gamma\) and \(t\) (Section~\ref{sec:riemann}). We call
\[
C_N(\gamma):=\sup\Bigl\{\Tr(-h^2\Delta-\kappa|x|^{-1}+\mu)_-^\gamma\big/\Phi_\gamma(h,\kappa,\mu)\ :\ h^2\mu/\kappa^2\in\cT_N\Bigr\}
\]
the \emph{\(N\)-level constant}. Then \(L(\gamma)=\sup_{N\ge1}C_N(\gamma)\), and \(C_1(\gamma)\) is also the best constant in \((\kappa^2/(4h^2)-\mu)_+^\gamma\le C\,\Phi_\gamma(h,\kappa,\mu)\), the inequality for the lowest eigenvalue alone (Proposition~\ref{prop:onelevel}). We say that the supremum in \eqref{eq:main-ineq} is \emph{attained at} \(t\) if equality holds in \eqref{eq:main-ineq} for parameters with \(h^2\mu/\kappa^2=t\).

\begin{theorem}\label{thm:main}
For \(0<\gamma<2/3\) let
\begin{equation}\label{eq:C1}
C_1(\gamma)=\frac{3\sqrt\pi\,(2\gamma/3)^{\gamma}\,(1-2\gamma/3)^{3/2-\gamma}}{2\,\Gamma(1+\gamma)\,\Gamma(3/2-\gamma)},
\end{equation}
and define the thresholds
\begin{align*}
\gamma_1&:=\sup\{\gamma\in(0,2/3):L(\gamma)=C_1(\gamma)\},\\
\gamma_2&:=\sup\{\gamma'\in(\gamma_1,2/3):L(\gamma)=C_2(\gamma)\text{ for all }\gamma\in(\gamma_1,\gamma']\}.
\end{align*}
By part~(b), \((0,\gamma_1]\) is exactly the set of exponents at which the one-level constant is sharp; \(\gamma_2\) is the right end of the maximal interval \((\gamma_1,\gamma_2]\) on which the two-level constant is sharp (part~(c)).
\begin{enumerate}
\item[(a)] \emph{Enclosures.} \(0.602780\le\gamma_1<0.602782\) and \(0.613350\le\gamma_2<0.613360\).
\item[(b)] \emph{One level.} \(L(\gamma)=C_1(\gamma)\) for \(0<\gamma\le\gamma_1\), and \(L(\gamma)>C_1(\gamma)\) for \(\gamma_1<\gamma<2/3\). For \(0<\gamma<\gamma_1\) the supremum in \eqref{eq:main-ineq} is attained only at \(t=(3-2\gamma)/12\). At \(\gamma=\gamma_1\) it is attained at \(t=(3-2\gamma_1)/12\) and on a nonempty compact subset of \((1/36,1/16)\), and nowhere else.
\item[(c)] \emph{Two levels.} \(L(\gamma)=C_2(\gamma)>C_1(\gamma)\) for \(\gamma_1<\gamma\le\gamma_2\). For \(\gamma_1<\gamma\le0.613350\) the supremum is attained, and only at points \(t\in(1/36,1/16)\).
\item[(d)] \emph{Three levels.} For \(0.613350\le\gamma\le0.613360\) the supremum is attained, and only at points \(t\in(1/64,1/36)\cup(1/36,1/16)\); hence \(L(\gamma)=\max\{C_2(\gamma),C_3(\gamma)\}\) there. At \(\gamma=\gamma_2\) both intervals contain maximisers and \(L(\gamma_2)=C_2(\gamma_2)=C_3(\gamma_2)\). There are exponents \(\gamma\) arbitrarily close to \(\gamma_2\) from above with \(L(\gamma)=C_3(\gamma)>C_2(\gamma)\). At \(\gamma=0.613360\) the supremum is attained only in \((1/64,1/36)\), and \(L(\gamma)=C_3(\gamma)>\max\{C_1(\gamma),C_2(\gamma)\}\).
\end{enumerate}
\end{theorem}

In floating point, \(\gamma_1\approx0.6027809\) and \(\gamma_2\approx0.6133551\), in line with the values \(0.6028\) and \(0.6134\) of \cite{FHN}; at \(\gamma_1\) the two-level maximiser sits at \(t\approx0.04670\), and \(L(\gamma_1)=C_1(\gamma_1)\approx1.01101\), \(L(\gamma_2)\approx1.00462\), \(C_1(\gamma_2)\approx0.99735\). Part~(b) is the three-dimensional counterpart of \cite[Theorem~2(b)]{FHN}. The difference from two dimensions is what takes over from the single level: there it is the semiclassical constant one, here it is the two-level constant, while \(C_1(\gamma_1)>1\).

\begin{corollary}\label{cor:diverge}
For \(0<\gamma<2/3\) the supremum in \eqref{eq:main-ineq} is attained; let \(N(\gamma)\) be the least \(N\) with \(C_N(\gamma)=L(\gamma)\). Then \(N(\gamma)\to\infty\) as \(\gamma\uparrow2/3\). More precisely, for every \(N\) there is \(\delta_N>0\) such that \(\max_{k\le N}C_k(\gamma)<L(\gamma)\) for \(2/3-\delta_N<\gamma<2/3\).
\end{corollary}

\paragraph{The rate.} Let \(\zeta(s,\theta)\) be the Hurwitz zeta function. For \(0<\gamma<1\) put
\[
D_\gamma:=-\zeta(2\gamma-2),\qquad B_\gamma:=2^\gamma\max_{0<\theta\le1}\zeta(-\gamma,\theta);
\]
both are positive, and the maximum is attained at a unique point \(\theta^*_\gamma\in(0,1)\) (Lemma~\ref{lem:theta}); \(\theta^*_{2/3}=0.37469869143442535\ldots\). For \(0<\gamma<2/3\) define \(s_*(\gamma)>0\) by
\begin{equation}\label{eq:sstar}
s_*(\gamma)^{2-3\gamma}=\frac{B_\gamma}{D_\gamma}\cdot\frac{1+\gamma}{3-2\gamma}.
\end{equation}
We write \(s=2\sqrt t=2h\sqrt\mu/\kappa\) for the scaled parameter of Section~\ref{sec:riemann}.

\begin{theorem}\label{thm:rate}
As \(\gamma\uparrow2/3\) the following hold.
\begin{enumerate}
\item[(a)] \(N(\gamma)\,s_*(\gamma)\to1\). More precisely, if the supremum in \eqref{eq:main-ineq} is attained at \(t\) and \(s=2\sqrt t\), then \(s/s_*(\gamma)\to1\) and the distance from \(1/s\) to \(\theta^*_{2/3}+\mathbb Z\) tends to \(0\), uniformly over all such \(t\).
\item[(b)] \(\log N(\gamma)=c/(2-3\gamma)+\kappa_{\mathrm{lev}}+o(1)\), where
\begin{gather*}
c:=\log\frac{D_{2/3}}{B_{2/3}}=\log\frac{-\zeta(-2/3)}{2^{2/3}\max_{\theta}\zeta(-2/3,\theta)},\\
\bigl|c-0.35764191053420387736473923632439825\bigr|<10^{-35},
\end{gather*}
and \(\kappa_{\mathrm{lev}}:=3/5-\ell'(2/3)/3\), where \(\ell(\gamma):=\log(D_\gamma/B_\gamma)\). In floating point, \(\kappa_{\mathrm{lev}}\approx-0.926078922\).
\item[(c)] \(P_\gamma\bigl(L(\gamma)-1\bigr)\sim B_\gamma\,\frac{2-3\gamma}{3-2\gamma}\,s_*(\gamma)^{1+\gamma}\), with \(P_\gamma\) as in \eqref{eq:P}. In particular \(\log\bigl(L(\gamma)-1\bigr)=-\frac{5c}{3(2-3\gamma)}+\log(2-3\gamma)+O(1)\).
\end{enumerate}
\end{theorem}

Ball arithmetic certifies \(c\) (Section~\ref{sec:rate-c}). The additive constant \(\kappa_{\mathrm{lev}}\) in part~(b) is independent of the Coulomb coupling. Its formula is exact, and its displayed value is a floating-point evaluation. Table~\ref{tab:rate} compares the level counts with Theorem~\ref{thm:rate}. Although that theorem locates all maximisers to relative error \(o(1)\), consecutive integer counts differ by one. The next theorem resolves their competition.

\begin{theorem}[Successive maximising windows]\label{thm:stairs}
There are an integer \(N_0\ge3\) and strictly increasing thresholds \((\gamma_N)_{N\ge N_0}\) tending to \(2/3\) with the following properties. At \(\gamma_N\) exactly the windows \(N,N+1\) attain \(L(\gamma_N)\), and
\[
\left.\frac{\mathrm d}{\mathrm d\gamma}\bigl(C_{N+1}(\gamma)-C_N(\gamma)\bigr)\right|_{\gamma=\gamma_N}>0 .
\]
On \((\gamma_N,\gamma_{N+1})\), window \(N+1\) alone attains the sharp constant. With \(c\) as in Theorem~\ref{thm:rate},
\[
\gamma_N=\frac23-\frac{c}{3\log N}+O\bigl((\log N)^{-2}\bigr),
\qquad
\gamma_{N+1}-\gamma_N\sim\frac{c}{3N(\log N)^2}.
\]
\end{theorem}

\begin{theorem}[All subcritical exponents]\label{thm:all-windows}
Put \(\gamma_0=0\). There is a strictly increasing sequence \(0<\gamma_1<\gamma_2<\cdots\uparrow2/3\) such that for each \(N\ge1\) window \(N\) alone attains \(L(\gamma)\) on \((\gamma_{N-1},\gamma_N)\), and precisely windows \(N,N+1\) attain \(L(\gamma_N)\). Each winning window contains a unique maximising scaled parameter \(s\) in its interior. The first two thresholds agree with those of Theorem~\ref{thm:main}. For every \(N\ge1\), \((C_{N+1}-C_N)'(\gamma_N)>0\). At \(\gamma=13/20\), the unique winning index is 498.
\end{theorem}
The endpoint \(13/20\) separates two proofs. Below it we compare logarithms of window maxima by convexity in the exponent. From \(13/20\) onwards, explicit bounds on the Abel--Plana integrals give a continuously increasing index for the transition between adjacent windows. Theorem~\ref{thm:stairs} supplies the asymptotic spacing of the resulting sequence.

\paragraph{Method and credits.} The question, the setting and the reduction to Riemann sums are those of \cite{FHN}, and the key device is their Lemma~3 \cite[p.~5]{FHN}, an AM--GM inequality that makes \((1+a/\gamma)_+^\gamma\) nondecreasing in \(\gamma\). In two dimensions they use it to reduce \(\gamma<\gamma_*\) to \(\gamma=\gamma_*\) \cite[\S2.6, (2.7)--(2.8), p.~8]{FHN}. We show that the substitution \(h^2=(1-2\gamma/3)x\), \(\beta=2\gamma/3\), with \(h\) the scaled parameter of \cite[\S2.2]{FHN} (called \(s\) below), does the same in three dimensions (Proposition~\ref{prop:mono}). As a result the set of exponents with \(L=C_1\) is an interval, and one check at each of two rational exponents locates its end. The same comparison, applied to intervals of exponents, handles the two-level regime. The one-level maximiser sits at \(t^*=(3-2\gamma)/12\), inside \(\cT_1\) (Proposition~\ref{prop:onelevel}). For small \(h\) we use the bound \(s\sum_nf(sn)\le\int f+s\max f\) for single-peaked \(f\) (Lemma~\ref{lem:peak}). Near \(\gamma_1\) it leaves a fixed margin, because \(C_1(\gamma_1)-1\approx0.011\), so no Abel--Plana analysis of the kind needed at \(\gamma=2/3\) in \cite{FHN} enters the proof of Theorem~\ref{thm:main}. The remaining compact range of \(h\) is covered by ball-arithmetic certificates (Section~\ref{sec:cert}), which take about thirty seconds; the script is an ancillary file of this note.

For Theorem~\ref{thm:rate} the margin \(L(\gamma)-1\) tends to zero, and an asymptotic analysis is needed. Its tool is the Abel--Plana identity of \cite[Lemma~7, p.~10]{FHN}, which they state and prove at \(\gamma=2/3\). Their proof works for every \(0<\gamma<1\) (Lemma~\ref{lem:ap}). It gives a two-term expansion of \(T_\gamma(s)-P_\gamma\) with an explicit remainder bound that is uniform in \(\gamma\) (Lemma~\ref{lem:two-term}): a non-oscillating term \(-D_\gamma s^{3-2\gamma}\), from the origin, and an oscillating term \(2^\gamma\zeta(-\gamma,\{1/s\})s^{1+\gamma}\), from the edge \(u=1\) of the integrand. Their exponents meet at \(\gamma=2/3\). The maximizing scales satisfy \(s/s_*(\gamma)\to1\) uniformly, where \(s_*(\gamma)\) maximizes the envelope \(s^{1+\gamma}(B_\gamma-D_\gamma s^{2-3\gamma})\), which tends to zero as \(\gamma\uparrow2/3\). Away from \(s_*(\gamma)\) we use \cite[Theorem~4]{FHN}.

To compare consecutive windows, we use the Abel--Plana identity before estimating its remainder. Its endpoint phase can vary independently of \(s\). Maximising over this phase gives a smooth function of real window number that agrees with the physical window values at integers. Near its peak this function has negative second derivative in the window number and positive mixed derivative in window number and \(\gamma\). The position at which adjacent window values agree consequently moves in one direction as \(\gamma\) increases.

Sections~\ref{sec:riemann}--\ref{sec:peak} give the Riemann-sum formulation and comparison bounds. Sections~\ref{sec:cert} and~\ref{sec:proofs} prove Theorem~\ref{thm:main} and Corollary~\ref{cor:diverge}. Section~\ref{sec:rate} proves Theorems~\ref{thm:rate} and~\ref{thm:stairs}. Sections~\ref{sec:finite-all} and~\ref{sec:effective-all} prove Theorem~\ref{thm:all-windows}.

\paragraph{Version history.} Version~2 added the level-count rate and version~3 the eventual staircase and its asymptotic spacing. Version~4 extends the ordering to the full subcritical interval.

\section{Riemann-sum form}\label{sec:riemann}

Following \cite[\S2.2, p.~5]{FHN}, the change of variables \(x\mapsto\kappa x/(2\mu)\) gives \(\Tr(-h^2\Delta-\kappa|x|^{-1}+\mu)_-^\gamma=\mu^\gamma\Tr(-s^2\Delta-2|x|^{-1}+1)_-^\gamma\) and the same identity for \(\Phi_\gamma\), with
\[
s:=2h\sqrt\mu/\kappa,\qquad s^2=4t .
\]
For \(d=3\), equations (2.4) and (2.5) of \cite[p.~7]{FHN} read
\[
\Tr(-s^2\Delta-2|x|^{-1}+1)_-^\gamma=s^{-3}\,T_\gamma(s),\qquad \Phi_\gamma(s,2,1)=s^{-3}P_\gamma,
\]
where
\begin{gather}
T_\gamma(s):=s\sum_{n\ge1}f_\gamma(sn)=s^{3-2\gamma}\sum_{n\ge1}n^{2-2\gamma}\bigl(1-s^2n^2\bigr)_+^\gamma,\qquad f_\gamma(u):=u^{2-2\gamma}\bigl(1-u^2\bigr)_+^\gamma,\label{eq:T}\\
P_\gamma:=\int_0^1f_\gamma(u)\dd u=\tfrac12B\bigl(\tfrac32-\gamma,1+\gamma\bigr)=\frac{2\,\Gamma(1+\gamma)\,\Gamma(3/2-\gamma)}{3\sqrt\pi}.\label{eq:P}
\end{gather}
(The term \(n\) of \(T_\gamma\) is the contribution of the \(n\)-th level, with its multiplicity \(n^2\).) Hence the ratio of the two sides of \eqref{eq:main-ineq} is
\[
R_\gamma(s):=T_\gamma(s)/P_\gamma,\qquad L(\gamma)=\sup_{s>0}R_\gamma(s).
\]
The \(n\)-th term of \(T_\gamma(s)\) is nonzero exactly when \(sn<1\). On the \emph{window}
\[
W_N:=[\,1/(N+1),\,1/N)\qquad(t\in\cT_N)
\]
exactly the terms \(n\le N\) are present, \(T_\gamma(s)=0\) for \(s\ge1\), and \(C_N(\gamma)=\sup_{s\in W_N}R_\gamma(s)\).

\begin{lemma}\label{lem:basic}
Let \(0<\gamma<1\).
\begin{enumerate}
\item[(a)] \((\gamma,s)\mapsto R_\gamma(s)\) is continuous on \((0,1)\times(0,\infty)\).
\item[(b)] \(R_\gamma(s)\to1\) as \(s\downarrow0\). In particular \(L(\gamma)\ge1\).
\item[(c)] \(C_N(\gamma)=\max_{s\in[1/(N+1),1/N]}R_\gamma(s)\) and \(\max_{k\le N}C_k(\gamma)=\max_{s\in[1/(N+1),1]}R_\gamma(s)\); both are continuous functions of \(\gamma\in(0,1)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For \(s\ge s_0>0\) only the terms \(n<1/s_0\) can be nonzero, and each is jointly continuous because \((\gamma,v)\mapsto v_+^\gamma\) is continuous on \((0,\infty)\times\R\); \(P_\gamma\) is continuous and positive. (b) Since \(2-2\gamma>0\), \(f_\gamma\) is continuous on \([0,\infty)\) and vanishes on \([1,\infty)\), so \(s\sum_nf_\gamma(sn)\) is a Riemann sum of \(\int_0^1f_\gamma\). (c) At \(s=1/N\) the \(N\)-th term vanishes, so by (a) the supremum over \(W_N\) equals the maximum over its closure; the maximum of a jointly continuous function over a fixed compact set depends continuously on the parameter.
\end{proof}

\section{The one-level constant}\label{sec:onelevel}

\begin{proposition}\label{prop:onelevel}
Let \(0<\gamma<2/3\) and \(T^{(1)}_\gamma(s):=s^{3-2\gamma}(1-s^2)_+^\gamma\), the term \(n=1\) of \(T_\gamma\). Then \(T_\gamma\ge T^{(1)}_\gamma\) on \((0,\infty)\), with equality on \([1/2,\infty)\). On \((0,\infty)\) the function \(T^{(1)}_\gamma\) has the unique maximiser
\[
s_\gamma^*=(1-2\gamma/3)^{1/2}\in(\sqrt5/3,1)\subset W_1,\qquad\text{that is,}\qquad t^*=(s^*_\gamma)^2/4=(3-2\gamma)/12\in(5/36,1/4),
\]
with maximum \(T^*_\gamma:=(1-2\gamma/3)^{3/2-\gamma}(2\gamma/3)^\gamma\). Consequently \(C_1(\gamma)=T^*_\gamma/P_\gamma\) is given by \eqref{eq:C1}, \(C_1(\gamma)\) is the best constant for the lowest eigenvalue alone, and \(L(\gamma)\ge C_1(\gamma)\).
\end{proposition}

\begin{proof}
With \(v=s^2\in(0,1)\), \(\log T^{(1)}_\gamma=(3/2-\gamma)\log v+\gamma\log(1-v)\) is strictly concave and stationary at \(v=1-2\gamma/3\). For \(\gamma<2/3\), \(v\in(5/9,1)\), so \(s^*_\gamma>1/2\). The lowest eigenvalue contributes \(\mu^\gamma(1/s^2-1)_+^\gamma=\mu^\gamma s^{-3}T^{(1)}_\gamma(s)\) in the scaled variables, which gives the last two claims. Formula \eqref{eq:C1} follows from \eqref{eq:P}.
\end{proof}

For instance \(C_1(0^+)=3\), \(C_1(0.602780)=1.011011\ldots\) and \(C_1(2/3)=0.93105\ldots\). We normalise by the one-level maximum:
\begin{equation}\label{eq:Q}
Q_\gamma(s):=T_\gamma(s)/T^*_\gamma,\qquad L(\gamma)=C_1(\gamma)\sup_{s>0}Q_\gamma(s).
\end{equation}
By Proposition~\ref{prop:onelevel}, \(Q_\gamma\le1\) on \([1/2,\infty)\) with equality only at \(s^*_\gamma\). So \(L(\gamma)=C_1(\gamma)\) if and only if \(Q_\gamma\le1\) on \((0,1/2)\).

\section{Monotonicity in the exponent}\label{sec:mono}

\begin{lemma}[{\cite[Lemma~3, p.~5]{FHN}}]\label{lem:fhn3}
For \(a\in\R\) and \(0<\beta<\beta'\), \((1+a/\beta)_+^\beta\le(1+a/\beta')_+^{\beta'}\). If \(1+a/\beta>0\), equality holds if and only if \(a=0\).
\end{lemma}

In two dimensions \cite[(2.8)]{FHN} the substitution \(h^2/4=(1-\gamma)x\) turns the normalised sum into a sum of terms \((1+a_k/\gamma)_+^\gamma\). In three dimensions the corresponding substitution uses \(\beta=2\gamma/3\), the exponent of the one-level maximiser.

\begin{proposition}\label{prop:mono}
For \(0<\gamma<3/2\) put \(\beta=2\gamma/3\) and, for \(x>0\), \(\widetilde Q_\gamma(x):=Q_\gamma\bigl(\sqrt{(1-\beta)x}\bigr)\). Then
\begin{equation}\label{eq:Qtilde}
\widetilde Q_\gamma(x)=x^{3/2}\sum_{n\ge1}n^2\Bigl[\Bigl(1+\frac{a_n(x)}{\beta}\Bigr)_+^{\beta}\Bigr]^{3/2},\qquad a_n(x):=\frac1{n^2x}-1 .
\end{equation}
Hence \(\gamma\mapsto\widetilde Q_\gamma(x)\) is nondecreasing on \((0,3/2)\) for every \(x>0\), and strictly increasing if \(x<1\).
\end{proposition}

\begin{proof}
With \(s^2=(1-\beta)x\) we have \(s^{3-2\gamma}=(1-\beta)^{3/2-\gamma}x^{3/2-\gamma}\) and \(1-s^2n^2=\beta\,xn^2\,(1+a_n(x)/\beta)\). Dividing \eqref{eq:T} by \(T^*_\gamma=(1-\beta)^{3/2-\gamma}\beta^\gamma\),
\[
\widetilde Q_\gamma(x)=x^{3/2-\gamma}\sum_{n\ge1}n^{2-2\gamma}(xn^2)^\gamma\Bigl(1+\frac{a_n(x)}\beta\Bigr)_+^\gamma ,
\]
which is \eqref{eq:Qtilde} because \(\gamma=3\beta/2\). Each term is nondecreasing in \(\beta\) by Lemma~\ref{lem:fhn3}. If \(x<1\) then \(a_1(x)>0\), so the term \(n=1\) is strictly increasing.
\end{proof}

In terms of \(s\): for \(0<\gamma\le\gamma'<3/2\) and \(s>0\),
\begin{equation}\label{eq:compare}
Q_\gamma(s)\le Q_{\gamma'}(s'),\qquad s':=s\sqrt{\frac{3-2\gamma'}{3-2\gamma}}\le s,
\end{equation}
with strict inequality if \(\gamma<\gamma'\) and \(s^2<1-2\gamma/3\); indeed both sides equal \(\widetilde Q\) at \(x=3s^2/(3-2\gamma)\). This is the three-dimensional form of \cite[(2.7)]{FHN}.

\begin{lemma}\label{lem:consequences}
\begin{enumerate}
\item[(a)] The set \(G:=\{\gamma\in(0,2/3):L(\gamma)=C_1(\gamma)\}\) is closed in \((0,2/3)\), and \(\gamma\in G\), \(0<\gamma'<\gamma\) imply \(\gamma'\in G\).
\item[(b)] If \(\gamma\in G\) and \(0<\gamma'<\gamma\), then \(Q_{\gamma'}(s)<1\) for every \(s\ne s^*_{\gamma'}\).
\item[(c)] Let \(0<g\le g'<2/3\) and \(S>0\). For every \(\gamma\in[g,g']\), \(\sup_{0<s\le S}Q_\gamma(s)\le\sup_{0<s\le S}Q_{g'}(s)\).
\item[(d)] Let \(0<g\le g'<2/3\), \(s_2>0\), and \(s_\gamma:=s_2\sqrt{(3-2\gamma)/(3-2g)}\). For every \(\gamma\in[g,g']\), \(Q_\gamma(s_\gamma)\ge Q_g(s_2)\) and \(s_2\sqrt{(3-2g')/(3-2g)}\le s_\gamma\le s_2\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \(G=\bigcap_{s>0}\{\gamma:Q_\gamma(s)\le1\}\), and each set is closed by Lemma~\ref{lem:basic}(a). If \(\gamma\in G\) and \(\gamma'<\gamma\), then \eqref{eq:compare} gives \(Q_{\gamma'}(s)\le Q_\gamma(s')\le1\). (b) On \([1/2,\infty)\setminus\{s^*_{\gamma'}\}\) this is Proposition~\ref{prop:onelevel}. For \(s<1/2\) we have \(s^2<1/4<1-2\gamma'/3\), that is \(x<1\) in Proposition~\ref{prop:mono}, so the term \(n=1\) increases strictly and \eqref{eq:compare} is strict: \(Q_{\gamma'}(s)<Q_\gamma(s')\le1\). (c) By \eqref{eq:compare} with \((\gamma,g')\), \(Q_\gamma(s)\le Q_{g'}(s')\) with \(s'\le s\le S\). (d) Apply \eqref{eq:compare} to \((g,\gamma)\) at \(s=s_2\).
\end{proof}

\section{Small \texorpdfstring{\(h\)}{h}: a single-peak Riemann bound}\label{sec:peak}

\begin{lemma}\label{lem:peak}
Let \(f:[0,\infty)\to[0,\infty)\) be integrable, nondecreasing on \([0,u^*]\) and nonincreasing on \([u^*,\infty)\). Then for every \(s>0\),
\[
s\sum_{n\ge1}f(sn)\le\int_0^\infty f(u)\dd u+s\,f(u^*).
\]
\end{lemma}

\begin{proof}
Let \(k:=\max\{n\ge0:sn\le u^*\}\). For \(1\le n\le k-1\), monotonicity gives \(sf(sn)\le\int_{sn}^{s(n+1)}f\), and for \(n\ge k+2\), \(sf(sn)\le\int_{s(n-1)}^{sn}f\). These integrals run over the disjoint sets \([s,sk]\) and \([s(k+1),\infty)\). The interval \(I=[sk,s(k+1)]\) contains \(u^*\), and \(f\ge\min\{f(sk),f(s(k+1))\}\) on \(I\). Hence the remaining terms satisfy \(sf(sk)+sf(s(k+1))\le\int_If+s\,f(u^*)\); if \(k=0\) only the term \(n=1\) remains and \(sf(s)\le sf(u^*)\).
\end{proof}

For \(0<\gamma<1\) the function \(f_\gamma\) of \eqref{eq:T} has this shape: \(\log f_\gamma(u)=(1-\gamma)\log v+\gamma\log(1-v)\) with \(v=u^2\) is concave on \((0,1)\), maximal at \(v=1-\gamma\), and \(f_\gamma=0\) on \([1,\infty)\). Therefore
\begin{equation}\label{eq:tail}
T_\gamma(s)\le P_\gamma+s\,m_\gamma,\qquad m_\gamma:=\max f_\gamma=\gamma^\gamma(1-\gamma)^{1-\gamma},\qquad s>0 .
\end{equation}
In particular \(Q_\gamma(s)<\ell\) for all \(0<s\le s_0\) as soon as \(P_\gamma+s_0m_\gamma<\ell\,T^*_\gamma\), that is \(s_0<(\ell\,C_1(\gamma)-1)P_\gamma/m_\gamma\). Near \(\gamma_1\), with \(\ell=1\), this covers \(s\le0.0077\). The bound degenerates when the target \(\ell\,C_1(\gamma)\) approaches one, which is the case at \(\gamma=2/3\) treated in \cite{FHN}; there the Abel--Plana representations of \cite[Lemmas~7 and~9]{FHN} are needed.

\section{The certificates}\label{sec:cert}

\begin{lemma}[box bound]\label{lem:box}
For \(0<p\le s\le q\),
\[
T_\gamma(s)\le U_\gamma(p,q):=q^{3-2\gamma}\sum_{n\ge1,\ pn<1}n^{2-2\gamma}\bigl(1-p^2n^2\bigr)^\gamma .
\]
\end{lemma}

\begin{proof}
\(s^{3-2\gamma}\le q^{3-2\gamma}\), \((1-s^2n^2)_+\le(1-p^2n^2)_+\), and terms with \(pn\ge1\) vanish for all \(s\ge p\).
\end{proof}

\paragraph{Arithmetic.} The checks use Arb ball arithmetic \cite{Arb} through python-flint \cite{pyflint} at 96 bits. A real number is a ball \([m\pm r]\); arithmetic, powers and the Gamma function return balls that contain the exact result, and a comparison \(x<y\) is accepted only if every point of \(x\) lies below every point of \(y\). Exponents and box endpoints are exact rationals. To certify \(T_\gamma<\tau\) on \([s_{\rm lo},s_{\rm hi}]\) for a ball \(\tau\), the interval is bisected until \(U_\gamma(p,q)<\tau\) holds on every box; the run aborts if a box narrower than \(10^{-9}\) (\(10^{-8}\) in Certificate~B, \(10^{-10}\) for the last check of Certificate~C) fails. Below a cutoff \(s_0\) the bound \eqref{eq:tail} is used instead, with \(s_0\) the largest point of a grid of mesh \(10^{-4}\) (Certificate~A) or \(10^{-5}\) (B, C) such that \(P_\gamma+s_0m_\gamma<\tau\). In every check the region is covered by finitely many boxes plus the tail, each with a bound strictly below the target, so the supremum over the region is strictly below the target.

\paragraph{Certificate A (\(\gamma_1\)).} Let \(a=0.602780\) and \(b=0.602782\).
\begin{enumerate}
\item[(A1)] \(Q_a<1\) on \((0,1/2]\): the tail bound with \(s_0=0.0077\), and \(10\,467\) boxes on \([0.0077,1/2]\).
\item[(A2)] \(\sup_{0<s\le1/3}Q_b(s)<1\): \(s_0=0.0077\) and \(1\,619\) boxes on \([0.0077,1/3]\).
\item[(A3)] \(Q_b(0.4321)>1\), with \(0.4321\in W_2\): \(T_b(0.4321)-T^*_b\in[1.34\cdot10^{-7}\pm4.1\cdot10^{-10}]\).
\end{enumerate}

\paragraph{Certificate B (two levels on \([b,0.613350]\)).} The interval \([b,0.613350]\) is covered by \(38\) consecutive intervals \([g,g']\) of lengths between \(1.6\cdot10^{-6}\) and \(2\cdot10^{-3}\), chosen adaptively. For each one:
\begin{enumerate}
\item[(B1)] a rational \(s_2\) (a floating-point maximiser of \(T_g\) on \(W_2\), rounded to seven decimals) satisfies \(s_2<1/2\) and \(9s_2^2(3-2g')\ge3-2g\), exactly; so the points \(s_\gamma\) of Lemma~\ref{lem:consequences}(d) lie in \(W_2\) for all \(\gamma\in[g,g']\);
\item[(B2)] the ball \(\ell:=Q_g(s_2)\) satisfies \(\ell>1\); the smallest value, on the first interval, is \(\ell-1=7.508\cdot10^{-7}\), and all others exceed \(3.4\cdot10^{-4}\);
\item[(B3)] \(\sup_{0<s\le1/3}Q_{g'}(s)<\ell\): tail cutoffs \(s_0\) between \(0.00327\) and \(0.00730\), and at most \(26\,703\) boxes per interval.
\end{enumerate}

\paragraph{Certificate C (the hand-over to three levels).} Let \(\sigma=0.613350\) and \(c=0.613360\).
\begin{enumerate}
\item[(C1)] (B1)--(B2) for \([g,g']=[\sigma,c]\) with \(s_2=0.4309750\): \(\ell=Q_\sigma(s_2)=1.0072895\ldots>1\).
\item[(C2)] \(\sup_{0<s\le1/4}Q_c(s)<\ell\): \(s_0=0.00326\) and \(4\,285\) boxes on \([0.00326,1/4]\).
\item[(C3)] \(Q_c<\ell\) on \([0.333331452,1/3]\) (one box). Since \(9\cdot0.333331452^2\le(3-2c)/(3-2\sigma)\), this interval contains \(\tfrac13\sqrt{(3-2c)/(3-2\gamma)}\) for every \(\gamma\in[\sigma,c]\).
\item[(C4)] \(s_3=0.30041\in W_3\) has \(Q_c(s_3)=1.0072976\ldots>1\), and \(T_c<T_c(s_3)\) on \([1/3,1/2]\) (\(6\,815\) boxes).
\end{enumerate}

The full run takes about thirty seconds; its output is reproduced in Appendix~\ref{app:output}. Two features keep the certificates small. By Lemma~\ref{lem:consequences}, each threshold needs only finitely many rational exponents. And the tail bound \eqref{eq:tail} disposes of all but about \(1/s_0\approx300\) windows, because the tail margin \(\ell\,C_1(\gamma)-1\) stays between about \(0.004\) and \(0.011\) on the whole range.

\section{Proofs}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b) and the enclosure of \(\gamma_1\)]
By (A1) and Proposition~\ref{prop:onelevel}, \(Q_a\le1\) everywhere, so \(a\in G\). By (A3), \(b\notin G\). By Lemma~\ref{lem:consequences}(a), \(G\) is a closed initial segment of \((0,2/3)\) containing \(a\) and not \(b\); hence \(G=(0,\gamma_1]\) with \(a\le\gamma_1<b\), and \(L(\gamma)>C_1(\gamma)\) for \(\gamma_1<\gamma<2/3\). For \(\gamma<\gamma_1\), Lemma~\ref{lem:consequences}(b) shows that \(s^*_\gamma\) is the only maximiser of \(Q_\gamma\); by \eqref{eq:Q} it is the only point where the supremum in \eqref{eq:main-ineq} is attained, and \(t=(s^*_\gamma)^2/4=(3-2\gamma)/12\).

At \(\gamma_1\), first, \(Q_{\gamma_1}(s)\le Q_b(s')<1\) for \(0<s\le1/3\) by \eqref{eq:compare} and (A2), and \(Q_{\gamma_1}<1\) on \([1/2,\infty)\setminus\{s^*_{\gamma_1}\}\). Second, take \(\gamma_n\downarrow\gamma_1\) with \(\gamma_n<b\). Since \(\gamma_n\notin G\), there are \(s_n\) with \(Q_{\gamma_n}(s_n)>1\). By the same two facts with \(\gamma_n\) in place of \(\gamma_1\), \(s_n\in(1/3,1/2)\). A subsequence converges to some \(\bar s\in[1/3,1/2]\), and \(Q_{\gamma_1}(\bar s)\ge1\) by Lemma~\ref{lem:basic}(a). As \(\gamma_1\in G\), \(Q_{\gamma_1}(\bar s)=1\), and \(\bar s\ne1/3,1/2\) by the first point. So the maximisers of \(Q_{\gamma_1}\) are \(s^*_{\gamma_1}\) together with the nonempty compact set \(\{s\in(1/3,1/2):Q_{\gamma_1}(s)=1\}\), which corresponds to a subset of \(t\in(1/36,1/16)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c), (d) and the enclosure of \(\gamma_2\)]
Let \(E:=\{\gamma\in(0,2/3):L(\gamma)=C_2(\gamma)\}\). Since \(E=\bigcap_{s>0}\{\gamma:R_\gamma(s)\le C_2(\gamma)\}\) and \(C_2\) is continuous (Lemma~\ref{lem:basic}(c)), \(E\) is closed in \((0,2/3)\). We say that window~2 \emph{dominates} at \(\gamma\) if \(\sup\{Q_\gamma(s):s\notin(1/3,1/2)\}<\max_{[1/3,1/2]}Q_\gamma\). Then the maximum over \([1/3,1/2]\) is attained, only at interior points, and these are the only maximisers of \(Q_\gamma\); in particular \(\gamma\in E\) and \(L(\gamma)=C_2(\gamma)\).

\emph{Window 2 dominates on \((\gamma_1,0.613350]\).} Let first \(\gamma\in(\gamma_1,b]\). Then (A2) and Lemma~\ref{lem:consequences}(c) give \(\sup_{s\le1/3}Q_\gamma<1\), and \(Q_\gamma\le1\) on \([1/2,\infty)\). Since \(\gamma\notin G\), \(\sup Q_\gamma>1\), so \(\max_{[1/3,1/2]}Q_\gamma=\sup Q_\gamma>1\ge\sup_{s\notin(1/3,1/2)}Q_\gamma\). For \(\gamma\) in a Certificate~B interval \([g,g']\), (B3) and Lemma~\ref{lem:consequences}(c) give \(\sup_{s\le1/3}Q_\gamma<\ell\); by (B1)--(B2) and Lemma~\ref{lem:consequences}(d), \(\max_{[1/3,1/2]}Q_\gamma\ge Q_\gamma(s_\gamma)\ge\ell>1\ge\sup_{s\ge1/2}Q_\gamma\). In both cases \(C_2(\gamma)/C_1(\gamma)=\max_{[1/3,1/2]}Q_\gamma>1\). Hence \((\gamma_1,0.613350]\subset E\) with \(C_2>C_1\) there, and \(\gamma_2\ge0.613350\).

\emph{Windows 2 and 3 on \([\sigma,c]\).} Let \(\gamma\in[\sigma,c]\). By (C1) and Lemma~\ref{lem:consequences}(d), \(\max_{[1/3,1/2]}Q_\gamma\ge\ell>1\ge\sup_{s\ge1/2}Q_\gamma\). By (C2) and Lemma~\ref{lem:consequences}(c), \(\sup_{s\le1/4}Q_\gamma<\ell\). By \eqref{eq:compare} and (C3), \(Q_\gamma(1/3)\le Q_c\bigl(\tfrac13\sqrt{(3-2c)/(3-2\gamma)}\bigr)<\ell\). So the maximum of \(Q_\gamma\) over \([1/4,1/2]\) exceeds all values outside, and it is attained only at points of \((1/4,1/3)\cup(1/3,1/2)\); thus \(L=\max\{C_2,C_3\}\) on \([\sigma,c]\), and \(C_2/C_1\ge\ell>1\). At \(c\), (C4) gives \(Q_c(s_3)>\max_{[1/3,1/2]}Q_c\) and \(Q_c(s_3)>1\), so the maximisers lie in \((1/4,1/3)\) only, \(L(c)=C_3(c)>C_2(c)>C_1(c)\), and \(c\notin E\).

\emph{The threshold \(\gamma_2\).} If \(\gamma_2>c\), then \((\gamma_1,\gamma']\subset E\) for some \(\gamma'>c\), contradicting \(c\notin E\). If \(\gamma_2=c\), then \((\gamma_1,c)\subset E\), and \(c\in E\) because \(E\) is closed; again a contradiction. So \(0.613350\le\gamma_2<c\). Since \(E\) is closed, \((\gamma_1,\gamma_2]\subset E\), which together with \(C_2/C_1>1\) on \((\gamma_1,c]\) proves~(c). By the maximality of \(\gamma_2\), every interval \((\gamma_2,\gamma_2+\varepsilon)\) contains some \(\gamma\notin E\). For such \(\gamma\le c\) we get \(L(\gamma)=C_3(\gamma)>C_2(\gamma)\). Letting these \(\gamma\) decrease to \(\gamma_2\), continuity of \(C_2\) and \(C_3\) gives \(C_3(\gamma_2)\ge C_2(\gamma_2)=L(\gamma_2)\ge C_3(\gamma_2)\). Both window maxima equal \(L(\gamma_2)/C_1(\gamma_2)\ge\ell\), while the values at \(1/4\), \(1/3\) and \(1/2\) are below \(\ell\), so both are attained at interior points. This proves~(d).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:diverge}]
By \cite[Theorem~1(b)]{FHN}, \(L(\gamma)>1\) for \(0<\gamma<2/3\). Since \(R_\gamma\) is continuous, tends to \(1\) as \(s\downarrow0\) and vanishes on \([1,\infty)\) (Lemma~\ref{lem:basic}), its supremum is a maximum, attained at some \(s\in W_N\) with \(N<\infty\); so \(N(\gamma)\) is finite. Fix \(N\). By \cite[Theorem~1(a)]{FHN} at \(\gamma=2/3\) (their Theorem~4, (2.14), p.~9), \(R_{2/3}(s)<1\) for every \(s>0\). Hence \(M_N(\gamma):=\max_{s\in[1/(N+1),1]}R_\gamma(s)=\max_{k\le N}C_k(\gamma)\) satisfies \(M_N(2/3)<1\). By Lemma~\ref{lem:basic}(c), \(M_N(\gamma)<1\) for \(\gamma\) in a neighbourhood of \(2/3\), and \(L(\gamma)\ge1\) by Lemma~\ref{lem:basic}(b). Hence \(C_k(\gamma)<L(\gamma)\) for all \(k\le N\), that is \(N(\gamma)>N\).
\end{proof}

The divergence part uses only Theorem~1(a) of \cite{FHN} at \(\gamma=2/3\) and the elementary limit \(R_\gamma(s)\to1\). Theorem~1(b), which \cite[\S2.3, p.~5]{FHN} derive from an asymptotic expansion in their companion work in preparation, is used only for the finiteness of \(N(\gamma)\). Lemma~\ref{lem:two-term} below gives such an expansion with an explicit oscillating coefficient, and with it Theorem~1(b) of \cite{FHN} without the companion work (Remark~\ref{rem:sigma}).

\section{Level counts near the critical exponent}\label{sec:rate}

Throughout this section \(0<\gamma<1\), and
\[
E_\gamma(s):=T_\gamma(s)-P_\gamma=P_\gamma\bigl(R_\gamma(s)-1\bigr),\qquad s>0 .
\]
For \(s>0\) let \(\theta_s\in(0,1]\) be the number with \(1/s-\theta_s\in\mathbb Z\): the fractional part of \(1/s\), except that \(\theta_s=1\) when \(1/s\in\N\).

\subsection{An Abel--Plana identity}

\begin{lemma}\label{lem:ap}
Let \(0<\gamma<1\) and \(F_\gamma(z):=z^{2-2\gamma}(1-z^2)^\gamma\), with principal powers. For every \(a>0\),
\begin{equation}\label{eq:ap}
E_\gamma(2\pi/a)=-2\sin(\pi\gamma)\int_0^\infty\frac{y^{2-2\gamma}(1+y^2)^\gamma}{e^{ay}-1}\dd y+2\,\mathrm{Re}\int_0^\infty\frac{-iF_\gamma(1+iy)}{e^{ay-ia}-1}\dd y .
\end{equation}
\end{lemma}

For \(\gamma=2/3\), where \(2\sin(\pi\gamma)=\sqrt3\), this is \cite[Lemma~7, p.~10]{FHN}, and the proof below is theirs \cite[pp.~10--11]{FHN}. What we add is the observation that the proof uses only the following properties of \(F_\gamma\), which hold for every \(0<\gamma<1\): \(F_\gamma\) is holomorphic on the strip \(0<\mathrm{Re}\,z<1\), since neither \(z\) nor \(1-z^2\) lies in \((-\infty,0]\) there; \(F_\gamma(\bar z)=\overline{F_\gamma(z)}\); \(|F_\gamma(z)|\le(1+|z|)^2\); and \(F_\gamma\) vanishes at \(0\) to order \(2-2\gamma>0\) and at \(1\) to order \(\gamma>0\).

\begin{proof}
Let \(h:=2\pi/a\). For \(0<\varepsilon<1/2\) and \(R>0\) let \(\Gamma_{\varepsilon,R}\) be the positively oriented boundary of \(\{\varepsilon<\mathrm{Re}\,z<1-\varepsilon,\ |\mathrm{Im}\,z|<R\}\), where \(\varepsilon\) is such that neither vertical side meets \(h\mathbb Z\). The function \(G_h(z):=\pi F_\gamma(z)\cot(\pi z/h)\) has residue \(hF_\gamma(nh)\) at \(z=nh\), so \((2\pi i)^{-1}\int_{\Gamma_{\varepsilon,R}}G_h(z)\dd z=h\sum_{\varepsilon<nh<1-\varepsilon}F_\gamma(nh)\). In the upper half-plane \(G_h=-i\pi F_\gamma-2\pi iF_\gamma/(e^{-iaz}-1)\), and in the lower one \(G_h=i\pi F_\gamma+2\pi iF_\gamma/(e^{iaz}-1)\). Cauchy's theorem for \(F_\gamma\) on the two halves of the rectangle, and conjugation, give
\[
h\sum_{\varepsilon<nh<1-\varepsilon}F_\gamma(nh)-\int_\varepsilon^{1-\varepsilon}F_\gamma(x)\dd x=-2\,\mathrm{Re}\int_{\Gamma^+_{\varepsilon,R}}\frac{F_\gamma(z)}{e^{-iaz}-1}\dd z,
\]
where \(\Gamma^+_{\varepsilon,R}\) is the upper half of \(\Gamma_{\varepsilon,R}\), run from \(1-\varepsilon\) to \(\varepsilon\). The upper horizontal side contributes \(O(R^2e^{-aR})\). On the vertical sides we use \(|e^w-1|\ge|w|/4\) for \(|w|\le1\) and \(|e^w-1|\ge e^{\mathrm{Re}\,w}-1\). Near \(y=\mathrm{Im}\,z=0\), the integrand on the left side is \(O(|\varepsilon+iy|^{1-2\gamma})=O(1+y^{1-2\gamma})\). On the right side it is bounded if \(a\notin2\pi\N\); if \(a\in2\pi\N\), then \(e^{-iaz}-1=e^{ay+ia\varepsilon}-1\) at \(z=1-\varepsilon+iy\), and the integrand is \(O(|\varepsilon+iy|^{\gamma-1})=O(y^{\gamma-1})\). These bounds hold uniformly for small \(\varepsilon\) and are integrable because \(0<\gamma<1\); for \(y\ge1\) the integrands are \(O((1+y)^2e^{-ay})\). Letting \(R\to\infty\) and then \(\varepsilon\to0\), and using \(F_\gamma(1)=0\), we get
\[
E_\gamma(h)=2\,\mathrm{Re}\Bigl(i\int_0^\infty\frac{F_\gamma(iy)}{e^{ay}-1}\dd y-i\int_0^\infty\frac{F_\gamma(1+iy)}{e^{ay-ia}-1}\dd y\Bigr).
\]
Finally \(F_\gamma(iy)=e^{i\pi(1-\gamma)}y^{2-2\gamma}(1+y^2)^\gamma\) and \(\mathrm{Re}\bigl(ie^{i\pi(1-\gamma)}\bigr)=-\sin(\pi\gamma)\).
\end{proof}

\subsection{A two-term expansion, uniform in the exponent}

\begin{lemma}\label{lem:two-term}
For \(0<\gamma<1\) and \(0<s\le1\),
\begin{equation}\label{eq:two-term}
E_\gamma(s)=\zeta(2\gamma-2)\,s^{3-2\gamma}+2^\gamma\zeta(-\gamma,\theta_s)\,s^{1+\gamma}+\rho_\gamma(s),\qquad|\rho_\gamma(s)|\le K(\gamma)\,s^{2+\gamma},
\end{equation}
where
\[
K(\gamma):=\frac{2\gamma\sin(\pi\gamma)\,\Gamma(5-2\gamma)\,\zeta(5-2\gamma)}{(2\pi)^{5-2\gamma}}+2^{1+\gamma}(2-\gamma)\Bigl(\frac{\Gamma(2+\gamma)\,\zeta(2+\gamma)}{(2\pi)^{2+\gamma}}+\frac{2\zeta(3)}{(2\pi)^3}\Bigr).
\]
Moreover \(\zeta(2\gamma-2)=-2\sin(\pi\gamma)\,\Gamma(3-2\gamma)\,\zeta(3-2\gamma)/(2\pi)^{3-2\gamma}<0\).
\end{lemma}

The function \(K\) is continuous on \((0,1)\), and only this is used below; in floating point \(K(2/3)=0.1080\ldots\) and \(K<1/8\) on \([1/2,2/3]\). Also in floating point, for \(\gamma\in\{0.62,2/3\}\) and \(s=1/(m+\theta)\) with \(m\in\{5,20,80,320\}\) and \(\theta\in\{0.37,0.8,1\}\), the ratio \(\rho_\gamma(s)/s^{2+\gamma}\) lies in \([-0.030,0.029]\).

\begin{proof}
Put \(a=2\pi/s\) in \eqref{eq:ap}. Expanding \(1/(e^{ay}-1)=\sum_{k\ge1}e^{-kay}\) gives, for \(\sigma>1\),
\begin{equation}\label{eq:bose}
\int_0^\infty\frac{y^{\sigma-1}}{e^{ay}-1}\dd y=\Gamma(\sigma)\,\zeta(\sigma)\,a^{-\sigma}.
\end{equation}

\emph{First term.} By Bernoulli's inequality, \(1\le(1+y^2)^\gamma\le1+\gamma y^2\). So, by \eqref{eq:bose}, the first term of \eqref{eq:ap} equals \(-2\sin(\pi\gamma)\Gamma(3-2\gamma)\zeta(3-2\gamma)a^{-(3-2\gamma)}-\rho_1\) with \(0\le\rho_1\le2\gamma\sin(\pi\gamma)\Gamma(5-2\gamma)\zeta(5-2\gamma)a^{-(5-2\gamma)}\). The functional equation
\[
\zeta(1-z)=2(2\pi)^{-z}\cos\bigl(\tfrac12\pi z\bigr)\Gamma(z)\zeta(z),\qquad z\ne0,1
\]
\cite[(25.4.1)]{DLMF}, at \(z=3-2\gamma\), where \(\cos(\tfrac12\pi z)=-\sin(\pi\gamma)\), gives the stated formula for \(\zeta(2\gamma-2)\) and shows that the main part is \(\zeta(2\gamma-2)s^{3-2\gamma}\). Since \(a^{-(5-2\gamma)}=(2\pi)^{-(5-2\gamma)}s^{5-2\gamma}\) and \(5-2\gamma>2+\gamma\), \(\rho_1\) is at most the first summand of \(K(\gamma)\) times \(s^{2+\gamma}\).

\emph{Second term.} For \(y>0\), \(1-(1+iy)^2=-2iy(1+iy/2)\) and \(\arg(-2iy)+\arg(1+iy/2)\in(-\pi/2,0)\). Hence
\[
F_\gamma(1+iy)=2^\gamma e^{-i\pi\gamma/2}y^\gamma\psi_\gamma(y),\qquad\psi_\gamma(y):=(1+iy)^{2-2\gamma}(1+iy/2)^\gamma .
\]
Replace \(\psi_\gamma\) by \(1\) first. Since \(|e^{-(ay-ia)}|<1\), we may expand \(1/(e^{ay-ia}-1)=\sum_{k\ge1}e^{-k(ay-ia)}\) and integrate term by term (the series of absolute values integrates to \(\Gamma(1+\gamma)\zeta(1+\gamma)a^{-1-\gamma}\)):
\[
2\,\mathrm{Re}\int_0^\infty\frac{-i\,2^\gamma e^{-i\pi\gamma/2}y^\gamma}{e^{ay-ia}-1}\dd y=\frac{2^{1+\gamma}\,\Gamma(1+\gamma)}{a^{1+\gamma}}\sum_{k\ge1}\frac{\cos\bigl(ka-\frac12\pi(1+\gamma)\bigr)}{k^{1+\gamma}} .
\]
Here \(ka=2\pi k/s\equiv2\pi k\theta_s\pmod{2\pi}\). Hurwitz's formula \cite[(25.11.9)]{DLMF},
\[
\zeta(1-\sigma,\theta)=\frac{2\Gamma(\sigma)}{(2\pi)^\sigma}\sum_{n\ge1}\frac{\cos\bigl(\frac12\pi\sigma-2n\pi\theta\bigr)}{n^\sigma},
\]
valid for \(\sigma>1\) and \(0<\theta\le1\), with \(\sigma=1+\gamma\) and \(\theta=\theta_s\), turns the right-hand side into \(2^\gamma(2\pi/a)^{1+\gamma}\zeta(-\gamma,\theta_s)=2^\gamma\zeta(-\gamma,\theta_s)s^{1+\gamma}\). For the error, \(\psi_\gamma(0)=1\), \(|\psi_\gamma(y)|=(1+y^2)^{1-\gamma}(1+y^2/4)^{\gamma/2}\le(1+y^2)^{1-\gamma/2}\) and \(|1+iy/2|\ge|1+iy|/2\), so
\[
|\psi_\gamma'(y)|=|\psi_\gamma(y)|\,\Bigl|\frac{(2-2\gamma)i}{1+iy}+\frac{\gamma i/2}{1+iy/2}\Bigr|\le(2-\gamma)(1+y^2)^{(1-\gamma)/2}.
\]
Hence \(|\psi_\gamma(y)-1|\le(2-\gamma)y(1+y^2)^{(1-\gamma)/2}\le(2-\gamma)(y+y^{2-\gamma})\), using \((1+y^2)^\beta\le1+y^{2\beta}\) for \(0\le\beta\le1\). With \(|e^{ay-ia}-1|\ge e^{ay}-1\) and \eqref{eq:bose}, the error is at most
\[
2^{1+\gamma}(2-\gamma)\int_0^\infty\frac{y^{1+\gamma}+y^2}{e^{ay}-1}\dd y=2^{1+\gamma}(2-\gamma)\bigl(\Gamma(2+\gamma)\zeta(2+\gamma)a^{-2-\gamma}+2\zeta(3)a^{-3}\bigr),
\]
which is at most the second summand of \(K(\gamma)\) times \(s^{2+\gamma}\), because \(a=2\pi/s\) and \(s^3\le s^{2+\gamma}\) for \(s\le1\).
\end{proof}

\subsection{The oscillating coefficient}

\begin{lemma}\label{lem:theta}
Let \(0<\gamma<1\). The function \(\theta\mapsto\zeta(-\gamma,\theta)\) is strictly concave on \((0,1]\), tends to \(\zeta(-\gamma,1)\) as \(\theta\downarrow0\), and has mean zero over \((0,1)\). Hence it has a unique maximiser \(\theta^*_\gamma\in(0,1)\), which is the unique zero of \(\zeta(1-\gamma,\cdot\,)\) in \((0,1)\), and \(B_\gamma>0\); also \(D_\gamma>0\). The functions \(\gamma\mapsto\theta^*_\gamma\), \(B_\gamma\), \(D_\gamma\) are \(C^\infty\) on \((0,1)\), and \(\ell(\gamma)=\log(D_\gamma/B_\gamma)\) satisfies
\begin{equation}\label{eq:ellprime}
\ell'(\gamma)=\frac{2\zeta'(2\gamma-2)}{\zeta(2\gamma-2)}-\log2+\frac{\partial_z\zeta(z,\theta^*_\gamma)|_{z=-\gamma}}{\zeta(-\gamma,\theta^*_\gamma)} .
\end{equation}
\end{lemma}

\begin{proof}
By \cite[(25.11.17)]{DLMF}, \(\partial_\theta\zeta(z,\theta)=-z\,\zeta(z+1,\theta)\) for \(z\ne0,1\) and \(\theta>0\). So \(\partial_\theta\zeta(-\gamma,\theta)=\gamma\zeta(1-\gamma,\theta)\) and \(\partial_\theta^2\zeta(-\gamma,\theta)=-\gamma(1-\gamma)\zeta(2-\gamma,\theta)<0\), as \(\zeta(2-\gamma,\theta)=\sum_{n\ge0}(n+\theta)^{\gamma-2}>0\). By \cite[(25.11.3)]{DLMF}, \(\zeta(-\gamma,\theta)=\zeta(-\gamma,\theta+1)+\theta^\gamma\to\zeta(-\gamma,1)\) as \(\theta\downarrow0\). The series in \cite[(25.11.9)]{DLMF} with \(\sigma=1+\gamma\) converges absolutely and uniformly in \(\theta\in(0,1]\), and each of its terms has mean zero over \((0,1)\). A function that is continuous on \([0,1]\), takes equal values at the endpoints and is strictly concave on \((0,1)\) has a unique maximiser; it is interior and is the unique zero of the derivative, and the maximum exceeds the mean, here \(0\). So \(B_\gamma>0\), and \(D_\gamma>0\) by Lemma~\ref{lem:two-term}.

By the integral representation \cite[(25.11.29)]{DLMF}, valid for \(z\ne1\) and \(\mathrm{Re}\,\theta>0\), and differentiation under the integral sign, \((z,\theta)\mapsto\zeta(z,\theta)\) is \(C^\infty\) on \((\R\setminus\{1\})\times(0,\infty)\). Since \(\partial_\theta\zeta(1-\gamma,\theta)=-(1-\gamma)\zeta(2-\gamma,\theta)<0\), the implicit function theorem shows that \(\gamma\mapsto\theta^*_\gamma\) is \(C^\infty\), and so are \(B_\gamma=2^\gamma\zeta(-\gamma,\theta^*_\gamma)\) and \(D_\gamma\). In the derivative of \(\log B_\gamma\) the term containing \(\mathrm d\theta^*_\gamma/\mathrm d\gamma\) vanishes, because \(\partial_\theta\zeta(-\gamma,\theta^*_\gamma)=0\); this gives \eqref{eq:ellprime}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rate}}

Put \(q:=2-3\gamma\) and \(p:=1+\gamma\), so that \(3-2\gamma=p+q\), and fix \(\gamma_0\in(1/2,2/3)\). Let \(\bar K:=\max_{[\gamma_0,2/3]}K\) and \(\underline B:=\min_{[\gamma_0,2/3]}B>0\). By Lemma~\ref{lem:two-term}, for \(\gamma_0\le\gamma<2/3\) and \(0<s\le1\),
\begin{equation}\label{eq:Efactor}
E_\gamma(s)=s^p\bigl(2^\gamma\zeta(-\gamma,\theta_s)-D_\gamma s^q+r_\gamma(s)\bigr),\qquad|r_\gamma(s)|\le\bar Ks .
\end{equation}
Below, \(o(1)\) stands for quantities that do not depend on \(s\) and tend to \(0\) as \(\gamma\uparrow2/3\), and ``for \(\gamma\) near \(2/3\)'' means for all \(\gamma\) in some interval \((g,2/3)\) with \(g<2/3\).

\emph{The envelope.} Let \(V_\gamma(s):=s^p(B_\gamma-D_\gamma s^q)\). Its only critical point in \((0,\infty)\) is \(s_*=s_*(\gamma)\) of \eqref{eq:sstar}, and \(V_\gamma(s_*)=B_\gamma\frac{q}{p+q}s_*^p>0\). For \(s=s_*e^y\), since \(e^{qy}-1\ge qy\),
\[
\frac{V_\gamma(s)}{V_\gamma(s_*)}=e^{py}\Bigl(1-\frac pq\bigl(e^{qy}-1\bigr)\Bigr)\le\varphi(py),\qquad\varphi(x):=e^x(1-x).
\]
The function \(\varphi\) increases on \((-\infty,0]\), decreases on \([0,\infty)\), and \(\varphi(0)=1\). As \(p\ge1\), for every \(\eta>0\) we get \(V_\gamma\le V_\gamma(s_*)\) on \((0,\infty)\) and
\begin{equation}\label{eq:env}
V_\gamma(s)\le(1-c_\eta)\,V_\gamma(s_*)\quad\text{if }|\log(s/s_*)|\ge\eta,\qquad c_\eta:=1-\max\{\varphi(\eta),\varphi(-\eta)\}>0 .
\end{equation}

\emph{The size of \(s_*\).} By \eqref{eq:sstar}, \(\log(1/s_*)=\tilde\ell(\gamma)/q\) with \(\tilde\ell(\gamma):=\ell(\gamma)+\log\frac{3-2\gamma}{1+\gamma}\). By Lemma~\ref{lem:theta}, \(\tilde\ell\) is \(C^\infty\), and \(\tilde\ell(2/3)=c>0\) (Section~\ref{sec:rate-c}). Hence \(s_*/q^m\to0\) as \(\gamma\uparrow2/3\), for every \(m\).

\emph{Lower bound.} Let \(n\) be an integer nearest to \(1/s_*-\theta^*_\gamma\) and \(s':=1/(n+\theta^*_\gamma)\). Then \(\theta_{s'}=\theta^*_\gamma\), so \(E_\gamma(s')\ge V_\gamma(s')-\bar Ks'^{p+1}\) by \eqref{eq:Efactor}. Since \(|1/s'-1/s_*|\le1/2\), we have \(|\log(s'/s_*)|\le s_*\) once \(s_*\le1\); so \(V_\gamma(s')/V_\gamma(s_*)\ge e^{-ps_*}(1-2ps_*)\) by the identity above, and \(\bar Ks'^{p+1}/V_\gamma(s_*)\le\bar Ke^{(p+1)s_*}(p+q)s_*/(\underline Bq)=o(1)\). Thus
\begin{equation}\label{eq:lower}
\max_{s>0}E_\gamma(s)\ge E_\gamma(s')\ge\bigl(1-o(1)\bigr)V_\gamma(s_*).
\end{equation}

\emph{Upper bounds.} Fix \(\eta\in(0,1)\) and let \(s_0:=\min\{1,(D_{2/3}-B_{2/3})/(4\bar K)\}\), which is positive because \(c>0\).
\begin{enumerate}
\item[(I)] \(0<s\le e^2s_*\). Since \(2^\gamma\zeta(-\gamma,\theta_s)\le B_\gamma\), \eqref{eq:Efactor} gives \(E_\gamma(s)\le V_\gamma(s)+\bar Ke^{2(p+1)}s_*^{p+1}=V_\gamma(s)+o(1)V_\gamma(s_*)\). By \eqref{eq:env}, \(E_\gamma(s)\le(1+o(1))V_\gamma(s_*)\) on (I), and \(E_\gamma(s)\le(1-c_\eta+o(1))V_\gamma(s_*)\) if also \(|\log(s/s_*)|\ge\eta\).
\item[(II)] \(e^2s_*\le s\le q^2\). Since \(p+q\ge5/3\), \(D_\gamma s^q\ge D_\gamma s_*^qe^{2q}=B_\gamma\frac p{p+q}e^{2q}\ge B_\gamma(1-\tfrac35q)(1+2q)\ge B_\gamma(1+q)\) for \(q\le1/3\). So \(D_\gamma s^q-B_\gamma\ge\underline Bq>\bar Kq^2\ge\bar Ks\) once \(q<\underline B/\bar K\), and \(E_\gamma(s)<0\) by \eqref{eq:Efactor}.
\item[(III)] \(q^2\le s\le s_0\). Here \(s^q\ge q^{2q}\), and \(D_\gamma q^{2q}-B_\gamma\to D_{2/3}-B_{2/3}\) as \(\gamma\uparrow2/3\), because \(q^{2q}=e^{2q\log q}\to1\) and \(B\), \(D\) are continuous. So for \(\gamma\) near \(2/3\), \(D_\gamma s^q-B_\gamma\ge D_\gamma q^{2q}-B_\gamma>(D_{2/3}-B_{2/3})/2>\bar Ks_0\ge\bar Ks\), and \(E_\gamma(s)<0\).
\item[(IV)] \(s_0\le s\le1\). By \cite[Theorem~4, (2.14), p.~9]{FHN}, ``For every \(h>0\), we have the strict inequality'' (2.14), whose \(h\) is our \(s\); that is, \(E_{2/3}(s)<0\) for every \(s>0\). By Lemma~\ref{lem:basic}(a) and the continuity of \(P_\gamma\), \(E\) is jointly continuous, so \(\max_{[s_0,1]}E_\gamma\) depends continuously on \(\gamma\), as in Lemma~\ref{lem:basic}(c). It is negative at \(\gamma=2/3\), hence for \(\gamma\) near \(2/3\).
\item[(V)] \(s\ge1\). Here \(E_\gamma(s)=-P_\gamma<0\).
\end{enumerate}

\emph{Location of the maximisers.} The supremum of \(R_\gamma\), hence of \(E_\gamma\), is attained (Corollary~\ref{cor:diverge}). For \(\gamma\) near \(2/3\), (I)--(V) and \eqref{eq:lower} give \(E_\gamma(s)<E_\gamma(s')\) whenever \(|\log(s/s_*)|\ge\eta\), because \(1-c_\eta+o(1)<1-o(1)\). So every maximiser \(s_m\) satisfies \(|\log(s_m/s_*)|<\eta\); as \(\eta\) was arbitrary, \(s_m/s_*\to1\) uniformly over the maximisers. By (I) and \eqref{eq:lower}, \(\max E_\gamma=(1+o(1))V_\gamma(s_*)\), which is the first claim of~(c).

\emph{The phase.} Let \(s_m\) be a maximiser. Since \(E_\gamma(s_m)>0\), \eqref{eq:Efactor} gives
\[
2^\gamma\zeta(-\gamma,\theta_{s_m})>D_\gamma s_m^q-\bar Ks_m\ge D_\gamma s_*^qe^{-q\eta}-\bar Ks_m=B_\gamma\tfrac p{p+q}e^{-q\eta}-\bar Ks_m ,
\]
so \(\max_\theta\zeta(-\gamma,\theta)-\zeta(-\gamma,\theta_{s_m})\to0\). By \cite[(25.11.3)]{DLMF} and the smoothness in the proof of Lemma~\ref{lem:theta}, the \(1\)-periodic extension of \(\theta\mapsto\zeta(-\gamma,\theta)\) from \((0,1]\) is jointly continuous in \((\gamma,\theta)\). If the distance from \(\theta_{s_m}\) to \(\theta^*_{2/3}+\mathbb Z\) did not tend to \(0\), a sequence \(\gamma_j\uparrow2/3\) with maximisers whose phases converge in \(\R/\mathbb Z\) to some \(\bar\theta\notin\theta^*_{2/3}+\mathbb Z\) would give \(\zeta(-2/3,\bar\theta)=\max_\theta\zeta(-2/3,\theta)\), contradicting the uniqueness in Lemma~\ref{lem:theta}. As \(1/s_m\equiv\theta_{s_m}\pmod 1\), this proves the phase statement in~(a).

\emph{The level count.} By Lemma~\ref{lem:basic}(c), \(C_N(\gamma)=L(\gamma)\) exactly when \([1/(N+1),1/N]\) contains a maximiser of \(R_\gamma\). The set of maximisers is compact; if \(s_+\) is its largest element, then \(N(\gamma)=\lceil1/s_+\rceil-1\), so \(1-s_+\le N(\gamma)s_+<1\). With \(s_+/s_*\to1\) this gives \(N(\gamma)s_*\to1\), which completes~(a). Then \(\log N(\gamma)=\log(1/s_*)+o(1)=\tilde\ell(\gamma)/q+o(1)\). Since \(\tilde\ell\) is \(C^1\) and \(2/3-\gamma=q/3\), \(\tilde\ell(\gamma)=c-\tilde\ell'(2/3)q/3+o(q)\), so \(\log N(\gamma)=c/q-\tilde\ell'(2/3)/3+o(1)\). Finally \(\tilde\ell'(2/3)=\ell'(2/3)-\frac2{5/3}-\frac1{5/3}=\ell'(2/3)-\frac95\), which gives~(b).

For the second claim of~(c), \(\log V_\gamma(s_*)=\log B_\gamma-\log(p+q)+\log q-p\tilde\ell(\gamma)/q\) and \(p\tilde\ell(\gamma)/q=(\frac53-\frac q3)(c+O(q))/q=\frac{5c}{3q}+O(1)\), while \(\log P_\gamma=O(1)\).\qed

\subsection{The constant \texorpdfstring{\(c\)}{c}}\label{sec:rate-c}

By \cite[(25.4.1)]{DLMF} at \(z=5/3\) and \cite[(25.11.9)]{DLMF} at \(\sigma=5/3\),
\[
c=\log\frac{\sqrt3\,\zeta(5/3)}{2^{5/3}\max_{\theta}\sum_{k\ge1}k^{-5/3}\cos(2\pi k\theta-5\pi/6)} .
\]
The third ancillary script encloses \(c\) in Arb ball arithmetic \cite{Arb,pyflint} at 256 bits. It finds exact decimals \(\theta_{\rm lo}<\theta_{\rm hi}\), with \(\theta_{\rm hi}-\theta_{\rm lo}=2\cdot10^{-42}\), such that \(\zeta(1/3,\theta_{\rm lo})>0>\zeta(1/3,\theta_{\rm hi})\); by Lemma~\ref{lem:theta}, \(\theta^*_{2/3}\in(\theta_{\rm lo},\theta_{\rm hi})\), and by concavity
\[
\zeta(-2/3,\theta_{\rm lo})\le\max_\theta\zeta(-2/3,\theta)\le\zeta(-2/3,\theta_{\rm lo})+(\theta_{\rm hi}-\theta_{\rm lo})\,\tfrac23\,\zeta(1/3,\theta_{\rm lo}).
\]
This yields the enclosure of \(c\) in Theorem~\ref{thm:rate}, and in particular \(c>0\), that is \(D_{2/3}>B_{2/3}\). (The weak inequality \(B_{2/3}\le D_{2/3}\) also follows from \cite[Theorem~4]{FHN} and Lemma~\ref{lem:two-term} at \(s=1/(n+\theta^*_{2/3})\), \(n\to\infty\).) The same script evaluates \eqref{eq:ellprime} in floating point with mpmath \cite{mpmath}, checks it against a numerical derivative of \(\ell\), checks the cosine-series form of \(c\), and computes Table~\ref{tab:rate}; it runs in about one second. Its output includes the enclosures
\begin{gather*}
D_{2/3}\in0.15519690003711989153901778473553702\pm4\cdot10^{-36},\\
B_{2/3}\in0.10853283164648839955442814499887951\pm2\cdot10^{-36},
\end{gather*}
and the floating-point value \(\ell'(2/3)=4.578236766846856\ldots\), which gives the value of \(\kappa_{\mathrm{lev}}\) in Theorem~\ref{thm:rate}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{cccccccc}
\toprule
\(\gamma\) & \(2-3\gamma\) & \(1/s_*(\gamma)\) & \(e^{c/(2-3\gamma)+\kappa_{\mathrm{lev}}}\) & \(N(\gamma)\) & phase & \(P_\gamma(L(\gamma)-1)\) & \(V_\gamma(s_*)\)\\
\midrule
\(0.630\) & \(0.110\) & \(9.96\) & \(10.23\) & \(9\) & \(0.351\) & \(1.876\cdot10^{-4}\) & \(1.682\cdot10^{-4}\)\\
\(0.635\) & \(0.095\) & \(16.71\) & \(17.09\) & \(15\) & \(0.357\) & \(6.626\cdot10^{-5}\) & \(6.168\cdot10^{-5}\)\\
\(0.640\) & \(0.080\) & \(33.97\) & \(34.62\) & \(32\) & \(0.361\) & \(1.665\cdot10^{-5}\) & \(1.600\cdot10^{-5}\)\\
\(0.645\) & \(0.065\) & \(95.66\) & \(97.14\) & \(94\) & \(0.365\) & \(2.367\cdot10^{-6}\) & \(2.328\cdot10^{-6}\)\\
\(0.650\) & \(0.050\) & \(500.21\) & \(506.11\) & \(498\) & \(0.368\) & \(1.147\cdot10^{-7}\) & \(1.143\cdot10^{-7}\)\\
\bottomrule
\end{tabular}
\caption{Floating-point values (not certified). The predicted level counts \(1/s_*(\gamma)\) and \(e^{c/(2-3\gamma)+\kappa_{\mathrm{lev}}}\) of Theorem~\ref{thm:rate}(a),(b); the level count \(N(\gamma)\) and the phase (fractional part of \(1/s\)) of the maximiser, found by direct maximisation over all windows \(N\le4/s_*(\gamma)\); and \(\max_sE_\gamma(s)=P_\gamma(L(\gamma)-1)\) against \(V_\gamma(s_*)=B_\gamma\frac{2-3\gamma}{3-2\gamma}s_*^{1+\gamma}\) of Theorem~\ref{thm:rate}(c).}\label{tab:rate}
\end{table}

In Table~\ref{tab:rate}, \(1/s\) at the maximiser lies between \(0.6\) and \(1.9\) below \(1/s_*(\gamma)\). Theorem~\ref{thm:rate}(a) controls the relative displacement \(s_*(\gamma)/s-1\). It also gives convergence of the phase to \(\theta^*_{2/3}=0.3747\ldots\).

\begin{remark}[The expansion quoted in {\cite[\S2.3]{FHN}}]\label{rem:sigma}
Let \(0<\gamma<2/3\) be fixed. Set \(r=\min\{3-2\gamma,2+\gamma\}>1+\gamma\). Lemma~\ref{lem:two-term} gives \(E_\gamma(s)=\sigma_\gamma(1/s)\,s^{1+\gamma}+O(s^r)\) as \(s\to0\), with the continuous \(1\)-periodic function \(\sigma_\gamma(X):=2^\gamma\zeta(-\gamma,\theta_{1/X})\), which equals \(2^\gamma\zeta(-\gamma,\{X\})\) for \(X\notin\mathbb Z\). Since \(\Tr(-s^2\Delta-2|x|^{-1}+1)_-^\gamma-\Phi_\gamma(s,2,1)=s^{-3}E_\gamma(s)\), this is an expansion of the form quoted in \cite[\S2.3, p.~5]{FHN} from their work in preparation, in which \(\sigma_\gamma\) is described as ``an (explicit) continuous, nonzero, 1-periodic function of mean zero'' but not written out. A continuous \(1\)-periodic coefficient is determined by such an expansion, so, provided that expansion holds as quoted, its \(\sigma_\gamma\) is the one above. Independently of that, Lemma~\ref{lem:two-term} gives \cite[Theorem~1(b)]{FHN}: at \(s_n=1/(n+\theta^*_\gamma)\), \(E_\gamma(s_n)=s_n^{1+\gamma}(B_\gamma+o(1))>0\) as \(n\to\infty\). This is the argument of \cite[\S2.3]{FHN}, now resting only on Lemma~\ref{lem:ap}.
\end{remark}

\subsection{Successive maximising windows}\label{sec:stairs}

For the proof of Theorem~\ref{thm:stairs}, write \(p=1+\gamma\), \(q=2-3\gamma\) and \(n_*=1/s_*(\gamma)\). The first issue is to interpolate the \emph{maximum} in each window. The uniform error in Lemma~\ref{lem:two-term} controls values, whereas comparing adjacent maxima requires control of derivatives. We obtain this control by rescaling the integrals in \eqref{eq:ap}.

\begin{lemma}[Interpolation of the window maxima]\label{lem:window-interpolation}
For all sufficiently large real \(n\) and \(\gamma\) sufficiently close to \(2/3\) from below, there is a smooth function \(M(n,\gamma)\) such that \(M(N,\gamma)=P_\gamma(C_N(\gamma)-1)\) at integer \(N\), and
\begin{equation}\label{eq:window-extension}
 M(n,\gamma)=n^{-p}\bigl(B_\gamma-D_\gamma v+u h(u,v,\gamma)\bigr),
 \qquad u=n^{-1},\quad v=n^{-q}.
\end{equation}
The function \(h\) is smooth with bounded derivatives on a parameter rectangle containing \(0\le u\le u_0\), \(0\le v\le1\) and \(\gamma\) in a closed neighbourhood of \(2/3\), for some \(u_0>0\).
\end{lemma}

\begin{proof}
Put \(y=sz\) in \eqref{eq:ap} and allow its phase \(\theta_s\) to take an independent value \(\theta\in[0,1]\). With \(\psi_\gamma(y)=(1+iy)^{2-2\gamma}(1+iy/2)^\gamma\) as in Lemma~\ref{lem:two-term}, the resulting expression is \(s^{p+q}A(s,\gamma)+s^p J(s,\theta,\gamma)\), where
\begin{align*}
 A(s,\gamma)&=-2\sin(\pi\gamma)\int_0^\infty
 \frac{z^{2-2\gamma}(1+s^2z^2)^\gamma}{e^{2\pi z}-1}\dd z,\\
 J(s,\theta,\gamma)&=2\,\mathrm{Re}\left[-i\,2^\gamma e^{-i\pi\gamma/2}
 \int_0^\infty\frac{z^\gamma\psi_\gamma(sz)}
 {e^{2\pi z-2\pi i\theta}-1}\dd z\right].
\end{align*}
At \(\theta=\theta_s\) this equals \(E_\gamma(s)\). The two coefficient evaluations in Lemma~\ref{lem:two-term} give \(A(0,\gamma)=-D_\gamma\) and \(J(0,\theta,\gamma)=b(\theta,\gamma):=2^\gamma\zeta(-\gamma,\theta)\), extended periodically at \(\theta=0\).

Set \(w=1+u\theta\) and first take \(v\in[0,1]\) independent of \(u\). Define
\[
 H(u,v,\theta,\gamma)=w^{-p}J(u/w,\theta,\gamma)
       +v w^{-(p+q)}A(u/w,\gamma).
\]
If \(n=N\) is an integer and \(v=u^q\), then \(s=u/w=1/(N+\theta)\) has the prescribed phase modulo one. Thus \(N^{-p}H=E_\gamma(s)\) on the closed window, including its endpoints by periodicity. Lemma~\ref{lem:basic}(c) identifies its maximum as \(P_\gamma(C_N-1)\).

Fix a compact interval \([\gamma_-,\gamma_+]\subset(1/2,1)\) about \(2/3\). Uniformly for \(\theta,v\in[0,1]\) and these \(\gamma\), as \(u\to0\),
\[
 H(u,v,\theta,\gamma)=b(\theta,\gamma)-vD_\gamma+O(|u|).
\]
Indeed \(|e^{2\pi z-2\pi i\theta}-1|\ge e^{2\pi z}-1\), and for \(|s|\le1\) the mean value bound on the real \(s\)-axis gives \(|\psi_\gamma(sz)-1|\le C|s|z(1+z)^C\) and \(|(1+s^2z^2)^\gamma-1|\le Cs^2z^2\). The resulting bounds are integrable at zero and decay exponentially at infinity. Also \(w^{-p},w^{-(p+q)}=1+O(|u|)\).

On each compact interior phase interval, \(H\) is jointly smooth, including at \(u=0\). To see this, extend the integrals to real \(s\) near zero. Both bases in \(\psi_\gamma(sz)\) have real part one. Any fixed number of \(s\)-derivatives produces polynomial growth in \(z\), and exponent derivatives may also introduce logarithms. Every phase derivative of the reciprocal edge denominator is bounded near zero on the interior phase interval and is \(O(e^{-2\pi z})\) at infinity. Near zero, integrable majorants for mixed derivatives of the two integrands are \(Cz^{1-2\gamma_+}(1+|\log z|)^k\) and \(Cz^{\gamma_-}(1+|\log z|)^k\), respectively. These estimates justify differentiation under the integral.

By Lemma~\ref{lem:theta}, \(b\) has a unique interior maximum and \(b_{\theta\theta}<0\) there. Choose a closed interval \(I\subset(0,1)\) about \(\theta^*_{2/3}\). By joint continuity of \(b\) on the closed phase interval, after shrinking the exponent interval there is a uniform positive gap from its maximum outside the interior of \(I\). The uniform value bound puts every maximiser of \(H\) inside \(I\) for small \(|u|\), uniformly in \(v,\gamma\). On \(I\), \(H_{\theta\theta}\) converges uniformly to \(b_{\theta\theta}<0\). Thus the maximising phase is unique and depends smoothly on \(u,v,\gamma\) by the implicit function theorem. The same reasoning applies on a slightly enlarged compact \(v\)-interval. The maximised function \(G=\max_\theta H\) satisfies \(G(0,v,\gamma)=B_\gamma-vD_\gamma\). Writing \(G= B_\gamma-vD_\gamma+uh\), with \(h=\int_0^1 G_u(\lambda u,v,\gamma)\dd\lambda\), proves \eqref{eq:window-extension} with \(M=n^{-p}G(u,u^q,\gamma)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stairs}]
\emph{Curvature.}
Put \(x=\log n,\ x_*=\log n_*\), and \(F(x,\gamma)=n^{p+1}M_n(n,\gamma)\). For the variables \(u,v\) in \eqref{eq:window-extension}, \(\partial_x=-u\partial_u-qv\partial_v\) at fixed \(\gamma\). Hence
\[
 F=-pB_\gamma+(p+q)D_\gamma v+u k,\qquad
 k=-(p+1)h-u h_u-qv h_v .
\]
The function \(k\) and its derivatives are bounded. At fixed \(n\), \(v_\gamma=3xv\), so
\[
 F_x=-q(p+q)D_\gamma v+O(u),\qquad
 F_\gamma=3(p+q)D_\gamma v\,x+O(1+ux).
\]
Restrict to \(|y|\le 1/10\), where \(y=x-x_*\), and let \(\gamma\uparrow2/3\). By \eqref{eq:sstar}, \((p+q)D_\gamma v=pB_\gamma e^{-qy}\). We have \(qx_*\to c>0\) by Theorem~\ref{thm:rate} and the definition of \(s_*\), so \(x\sim c/q\) and \(u=o(q^j)\) for every fixed \(j>0\), uniformly on this interval. In particular \(F=pB_\gamma(e^{-qy}-1)+O(u)\), and
\begin{align}
 \frac{n^{p+2}M_{nn}}{pB_\gamma q}
 &=\frac{F_x-(p+1)F}{pB_\gamma q}
   =-1+(p+1)y+O(q+u/q),\label{eq:stair-curvature}\\
 \frac{n^{p+1}M_{n\gamma}}{pB_\gamma x}
 &=\frac{F_\gamma-xF}{pB_\gamma x}=3+o(1).\label{eq:stair-crossing}
\end{align}
The first line uses \((e^{-qy}-1)/q=-y+O(q)\). In the second line the term \(-xF\) comes from differentiating \(n^{-p-1}\) at fixed \(n\). Since \(p+1\to8/3\), these estimates give \(M_{nn}<0\) and \(M_{n\gamma}>0\) on the whole interval. At \(y=-1/10\) and \(1/10\) the signs of \(F\) are respectively positive and negative. The strict maximum in this interval occurs at a unique real index \(m=m(\gamma)\). At \(m\), the equation \(F=0\) gives
\[
 |\log(m/n_*)|=O(1/(qn_*)),
\]
since \(m\asymp n_*\) and \(|\partial_y e^{-qy}|\asymp q\) on the interval. In particular \([m-1,m+1]\) lies in its interior for all sufficiently small \(q\).

\emph{Adjacent windows.}
For each real \(a\) such that the unit interval \([a,a+1]\) lies in the curvature region, set
\[
 \Delta(a,\gamma)=M(a+1,\gamma)-M(a,\gamma)
                 =\int_0^1 M_n(a+r,\gamma)\dd r .
\]
Equations \eqref{eq:stair-curvature} and \eqref{eq:stair-crossing} give \(\Delta_a<0\) and \(\Delta_\gamma>0\) by integration. As \(M\) increases up to \(m\) and decreases after \(m\) in this region, \(\Delta(m-1,\gamma)>0>\Delta(m,\gamma)\). There is a unique zero \(\nu(\gamma)\in(m-1,m)\). It is smooth with \(\nu'=-\Delta_\gamma/\Delta_a>0\), and tends to infinity.

Each globally maximising window contains a physical maximiser in its closure by Lemma~\ref{lem:basic}(c), and at least one such maximiser exists by Corollary~\ref{cor:diverge}. At such a point \(1/s=N+O(1)\). Theorem~\ref{thm:rate}(a) therefore gives \(\log(N/n_*)=o(1)\) uniformly over all globally maximising windows. They and the integers nearest \(\nu\) are thus all in \(|y|<1/20\) for sufficiently small \(q\). Every intervening unit interval lies within \(|y|\le1/10\). On these intervals \(\Delta(N,\gamma)\) is positive to the left of \(\nu\) and negative to its right. It follows that \(\lceil\nu\rceil\) is the sole winning window when \(\nu\) is nonintegral. When \(\nu=N\) the winners are exactly \(N,N+1\), and their difference \(C_{N+1}-C_N=\Delta(N,\gamma)/P_\gamma\) has derivative \(\Delta_\gamma(N,\gamma)/P_\gamma>0\) at the tie. Since \(\nu\) is strictly increasing with limit infinity, its inverse defines the required thresholds \(\gamma_N=\nu^{-1}(N)\) for every sufficiently large integer \(N\).

\emph{Spacing.}
The bound on \(m/n_*\) gives \(\log\nu=x_*+O(1/(qn_*))\), and \eqref{eq:sstar} gives \(qx_*=\log((p+q)D_\gamma/(pB_\gamma))=c+O(q)\). At \(\gamma_N\) this yields the stated expansion of \(\gamma_N\). To resolve the spacing, use \(y=o(1)\) uniformly on \([\nu,\nu+1]\) in \eqref{eq:stair-curvature} and \eqref{eq:stair-crossing}. There,
\[
 M_{nn}=-(1+o(1))pB_\gamma q\,\nu^{-p-2},\qquad
 M_{n\gamma}=(3+o(1))pB_\gamma(\log\nu)\nu^{-p-1}.
\]
Taking the ratio of their integrals gives \(\nu'=(3+o(1))\nu\log\nu/q\). Since \(q\log\nu\to c\), the inverse derivative at \(z=\nu(\gamma)\) is asymptotic to \(c/[3z(\log z)^2]\). The mean value theorem on \([N,N+1]\) gives the spacing in Theorem~\ref{thm:stairs}.
\end{proof}

\input{coulomb-riesz-3d-all-windows}

\section{Remarks}\label{sec:remarks}

\paragraph{Window maxima.} Table~\ref{tab:windows} lists floating-point values of the normalised window maxima \(\max_{W_N}Q_\gamma=C_N(\gamma)/C_1(\gamma)\). They are not certified and serve only as illustration. The crossings at \(\gamma_1\) (windows~1 and~2) and at \(\gamma_2\) (windows~2 and~3) are visible, and at \(\gamma=0.63\) the entries still increase at the eighth window, in line with Corollary~\ref{cor:diverge}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lcccccccc}
\toprule
\(\gamma\) & \(N=1\) & \(2\) & \(3\) & \(4\) & \(5\) & \(6\) & \(7\) & \(8\)\\
\midrule
\(0.5000\) & \(1\) & \(0.92997\) & \(0.90583\) & \(0.89400\) & \(0.88712\) & \(0.88270\) & \(0.87965\) & \(0.87744\)\\
\(0.6000\) & \(1\) & \(0.99808\) & \(0.99498\) & \(0.99287\) & \(0.99143\) & \(0.99040\) & \(0.98964\) & \(0.98907\)\\
\(0.6028\) & \(1\) & \(1.00001\) & \(0.99756\) & \(0.99575\) & \(0.99448\) & \(0.99357\) & \(0.99289\) & \(0.99236\)\\
\(0.6100\) & \(1\) & \(1.00498\) & \(1.00419\) & \(1.00318\) & \(1.00237\) & \(1.00175\) & \(1.00126\) & \(1.00088\)\\
\(0.6134\) & \(1\) & \(1.00732\) & \(1.00733\) & \(1.00671\) & \(1.00612\) & \(1.00563\) & \(1.00524\) & \(1.00493\)\\
\(0.6200\) & \(1\) & \(1.01188\) & \(1.01345\) & \(1.01358\) & \(1.01342\) & \(1.01320\) & \(1.01300\) & \(1.01282\)\\
\(0.6300\) & \(1\) & \(1.01879\) & \(1.02276\) & \(1.02405\) & \(1.02456\) & \(1.02477\) & \(1.02486\) & \(1.02489\)\\
\bottomrule
\end{tabular}
\caption{Floating-point window maxima \(C_N(\gamma)/C_1(\gamma)\) (not certified). The sharp constant is \(L(\gamma)=C_1(\gamma)\) times the largest entry of the full row (all \(N\)).}\label{tab:windows}
\end{table}

\paragraph{Maximising scales.} Theorem~\ref{thm:main} locates the windows at the first transitions. The strict concavity proved in Section~\ref{sec:finite-all} now gives exactly one maximising scale inside each winning window, including both windows at a tie. The result concerns the scaled parameter \(s=2h\sqrt{\mu}/\kappa\), since different triples \((h,\kappa,\mu)\) may yield the same \(s\).

\paragraph{Independent checks.} An independent verification, with its own bounds (mean-value and monotone boxes, and a trapezoid tail bound that uses the concavity of \(f_\gamma\) for \(\gamma\ge1/2\)) in 128-bit ball arithmetic, reproduces both enclosures and sharpens them to
\[
\gamma_1\in(0.6027809095,\,0.6027809115),\qquad \gamma_2\in(0.6133550855,\,0.6133550875).
\]
It also certifies an envelope bound on the \(\gamma\)-derivatives of the window maxima, with margin at least \(0.22\), showing that \(\log\bigl(C_3(\gamma)/C_2(\gamma)\bigr)\) is strictly increasing on \([0.60278,0.61336]\). So \(C_2\) and \(C_3\) cross only once there, and \(C_3>C_2\) on \((\gamma_2,0.613360]\). The script for these checks is included as the second ancillary file, \texttt{pei-2026-coulomb-riesz-3d-sharp-constant-independent-check.py} (stages \texttt{g1}, \texttt{g2} and \texttt{env}); it is not part of the main certificate, and Theorem~\ref{thm:main} does not rely on it.

\paragraph{The junction at 498 levels.} The finite certificate gives rational enclosures for the transitions up to and including \(\gamma_{497}\). The proof on \([13/20,2/3)\) then identifies the order and transversality of the crossings from \(\gamma_{498}\) onwards without enclosing each of these infinitely many exponents individually.

\paragraph{Data availability.} The certificate script
\begin{center}\texttt{pei-2026-coulomb-riesz-3d-sharp-constant-certificate.py}\end{center}
is an ancillary file of this note. It is self-contained, requires Python and python-flint (tested with python-flint~0.9.0 on Python~3.13), and reproduces Certificates~A--C. The third ancillary file, \texttt{pei-2026-coulomb-riesz-3d-level-count-constant.py}, certifies the enclosure of \(c\) in Theorem~\ref{thm:rate} and reproduces the floating-point value of \(\kappa_{\mathrm{lev}}\) and Table~\ref{tab:rate}; it requires python-flint, mpmath and NumPy and runs in about one second. The additional data for Sections~\ref{sec:finite-all} and~\ref{sec:effective-all} accompany the source archive. With python-flint installed, run \texttt{python finite-windows/replay.py} to reproduce the ten blocks and compare their outputs with the stored rational enclosures. Run \texttt{python pei-2026-coulomb-riesz-3d-effective-tail.py} to reproduce the interval estimates at the critical end. The archive also includes a separate 192-bit verifier for the finite brackets and a 112-bit check of the main tail coefficient enclosures. Use ordinary Python with assertions enabled.

\appendix
\section{Certificate output}\label{app:output}

Abridged output of the certificate script, from one run with python-flint~0.9.0. Part~B shows its first and last three intervals, and two long lines are wrapped. The endpoints of the \(\gamma\)-intervals are rounded to seven decimals in print; the run uses exact rationals.

{\footnotesize
\begin{verbatim}
python-flint ball arithmetic, 96-bit precision
Part A: the one-level threshold gamma_1
  g = 0.602780: C1 = 1.011011938; Q < 1 on (0, 0.0077] by (R) and on
    [0.0077, 1/2] by 10467 boxes
  g = 0.602782: Q < 1 on (0, 0.0077] by (R) and on [0.0077, 1/3] by 1619 boxes
  g = 0.602782: T(h = 0.4321) - T1 = [1.34e-7 +/- 4.07e-10] > 0 (window 2)
  => gamma_1 in [0.602780, 0.602782)
Part B: the two-level regime on [0.602782, 0.613350]
  [0.6027820, 0.6032820]: ell - 1 = [7.508e-7 +/- 3.99e-11], h0 = 0.00730, 1717 boxes
  [0.6032820, 0.6042820]: ell - 1 = [0.0003454 +/- 4.40e-8], h0 = 0.00663, 1967 boxes
  [0.6042820, 0.6062820]: ell - 1 = [0.001035 +/- 3.57e-7], h0 = 0.00530, 2777 boxes
  ...
  [0.6133445, 0.6133465]: ell - 1 = [0.007286 +/- 2.27e-7], h0 = 0.00327, 12561 boxes
  [0.6133465, 0.6133484]: ell - 1 = [0.007287 +/- 1.22e-7], h0 = 0.00327, 18617 boxes
  [0.6133484, 0.6133500]: ell - 1 = [0.007288 +/- 4.70e-7], h0 = 0.00327, 26703 boxes
  => 38 gamma-boxes cover [0.602782, 0.613350]; smallest ell - 1 = [7.508e-7 +/- 3.99e-11]
Part C: the hand-over to three levels on [0.613350, 0.613360]
  window-2 lower bound ell = 1.007289570 (from h = 0.4309750 at g = 0.613350)
  g = 0.613360: Q < ell on (0, 0.00326] by (R) and on [0.00326, 1/4] by 4285 boxes
  g = 0.613360: Q < ell on [0.333331452, 1/3] by 1 box(es); this covers h = 1/3
    for every g in [0.613350, 0.613360]
  g = 0.613360: T(h = 0.30041) / T1 = 1.007297626 exceeds window 1 and,
    by 6815 boxes, all of window 2
  => gamma_2 in [0.613350, 0.613360); level 3 takes over
All checks passed in 28.8 s.
\end{verbatim}
}
In the script, \texttt{h} denotes the scaled parameter \(s\), \texttt{T1} is \(T^*_\gamma\), \texttt{h0} is the tail cutoff \(s_0\), and (R) refers to \eqref{eq:tail}.

\end{document}

%% file: coulomb-riesz-3d-all-windows.tex
\subsection{The finite sequence of crossings}\label{sec:finite-all}

Write \(g=\gamma\) and, in this subsection only, \(t=s^2\). Comparing the window optima of \(T_g\) is equivalent to comparing those of \(R_g=T_g/P_g\). For \(t\in[(N+1)^{-2},N^{-2}]\) the unnormalised sum and its optimal logarithm are
\[
 T_{N,g}(t)=t^{3/2-g}\sum_{k=1}^N k^2(k^{-2}-t)^g,\qquad
 f_N(g)=\sup_t\log T_{N,g}(t)=\log(P_g C_N(g)).
\]
Here and below a zero summand is included by continuity, and \(\log0=-\infty\). For fixed \(g\in(0,1)\), the sum after the factor \(t^{3/2-g}\) is positive and concave in the open window. Its logarithm is concave, and the term \((3/2-g)\log t\) is strictly concave. Hence the log value has at most one maximum, including the endpoints by continuity where finite. At an integer \(x=1/s\), an increment \(\delta>0\) adds a new summand of order \(\delta^g\) with a positive coefficient, while earlier summands change by \(O(\delta)\). Since \(g<1\), a physical global maximiser cannot occur at a window endpoint. Each winning window therefore has one maximising scale in its interior. For fixed \(t\) with a positive sum, \(\log T\) is a logarithm of a sum of exponentials of affine functions of \(g\), hence convex in \(g\). The supremum \(f_N\) is convex as well. This gives both a useful interval comparison and a test that a crossing is unique.

\paragraph{Endpoint bounds.}
At \(x=t^{-1/2}\in(N,N+1)\) put \(a_k=x^2/k^2-1\), \(w_k=k^2 a_k^g\), \(W=\sum w_k\). Then
\[
 T=x^{-3} W,\qquad
 h=\frac{\sum w_k(2g/a_k-(3-2g))}{W},\qquad
 \partial_t\log T=-\tfrac12 x^2 h,\qquad
 \partial_g\log T=\frac{\sum w_k\log a_k}{W}.
\]
An interior trial \(x\) gives a lower bound on \(f_N\). Its log value plus \(\frac12 x^2|h|\) times the \(t\)-width of the window is an upper bound by concavity. When sharper enclosures are needed, opposite strict signs of \(h\) at two interior rational or ball-enclosed radii bracket the unique optimum by the same concavity. The tangent bound then uses the width of that bracket, which contains the trial point. The weighted logarithmic moment on the bracket encloses the exponent derivative at the maximizing point. The checker uses floating-point Newton iteration only to propose interior points. Every value, tangent and stationarity bracket entering a comparison is enclosed in ball arithmetic.

\paragraph{Tail and interior of an exponent cell.}
Let \(p=1+g\), \(q=2-3g\), \(s_0=1/K\), where integer \(K\) is the first unenumerated window. At each endpoint of a cell use a tangent to the concave phase coefficient \(b(\theta)=2^g\zeta(-g,\theta)\) at an interior trial \(\theta\) to bound its maximum above by \(b_+=b(\theta)+|b'(\theta)|\). In Lemma~\ref{lem:two-term} let \(k_g\) denote the remainder constant. The checker verifies \(pb_+-(p+q)D_g s_0^q>0\). Thus \(s^p(b_+-D_gs^q+k_gs)\) increases on \(0<s\le s_0\). An upper bound for \(\sup_{N\ge K}f_N\) at this exponent is
\[
 \log\bigl(P_g+s_0^p(b_+-D_gs_0^q+k_gs_0)\bigr).
\]
On any closed exponent cell, the chord through upper endpoint values bounds a competitor's convex \(f_j\), including the convex supremum over the entire tail. A fixed trial \(t_i\) for a candidate \(i\) gives a lower tangent in \(g\) to \(\log T_{i,g}(t_i)\) at either endpoint. If it exceeds the upper chord at both endpoints, \(j\) is eliminated on the whole cell. Elimination persists on subcells.

The program bisects cells until all competitors except one or two adjacent indices are eliminated. For a surviving pair \(i,i+1\) on \([l,r]\), it brackets the interior maximizers for \(i+1\) at \(l\) and \(i\) at \(r\), and verifies that the lower derivative bound for \(f_{i+1}\) at \(l\) exceeds the upper derivative bound for \(f_i\) at \(r\). Convexity bounds all interior subgradients by these endpoint slopes. Thus \(f_{i+1}-f_i\) increases strictly throughout that cell. At an interior parameter its derivative exists by uniqueness of the maximizers: in the compact window the maximum-value derivative is the partial \(g\)-derivative at the optimum. The latter extends to a vanishing summand by \(a^g\log a\to0\); the all-zero endpoint in window one is separated from a positive maximum. Equivalently the derivative formula follows by squeezing difference quotients between the fixed and displaced maximisers. The sign test therefore proves a positive derivative at a tie. Since \(f_{i+1}-f_i=\log(C_{i+1}/C_i)\), a positive derivative of this log difference gives \((C_{i+1}-C_i)'>0\) there. Strict comparisons at cell boundaries give the winner on each side of a crossing.

\paragraph{Certified coverage.}
The checker uses exact rational exponent keys in units of \(10^{-12}\) and 128-bit Arb arithmetic. In the table the cutoff \(K\) means that all \(N\ge K\) are bounded together. The first and last indices are the unique winners at the two endpoints. Each line includes all intervening pairs in order. Bisection localises each recorded crossing to a disjoint rational interval of width at most \(10^{-10}\).
\begin{center}\small
\begin{tabular}{ccccr}
\toprule
Left exponent & Right exponent & Cutoff \(K\) & Endpoint winners & Verified cells\\
\midrule
.602780 & .613350 &  16 & 1,\ 2     & 11\\
.613350 & .630000 &  24 & 2,\ 9     & 17\\
.630000 & .635000 &  40 & 9,\ 15    & 10\\
.635000 & .640000 &  72 & 15,\ 32   & 25\\
.640000 & .645000 & 160 & 32,\ 94   & 124\\
.645000 & .647000 & 260 & 94,\ 166  & 248\\
.647000 & .648000 & 340 & 166,\ 230 & 303\\
.648000 & .649000 & 465 & 230,\ 331 & 612\\
.649000 & .649500 & 550 & 331,\ 404 & 539\\
.649500 & .650000 & 675 & 404,\ 498 & 796\\
\bottomrule
\end{tabular}
\end{center}
The checks use strict interval comparisons at both endpoints, including shared endpoints. The first two thresholds are therefore the thresholds of Theorem~\ref{thm:main}. In particular \(13/20\) belongs to the interior of the 498-level regime after joining the two exponent ranges in the next subsection. In all, the ten blocks contain 2,685 accepted cells. For example,
\[
 .618885037873<\gamma_3<.618885037933,\qquad
 .649997779606<\gamma_{497}<.649997779665 .
\]

\input{coulomb-riesz-3d-effective-tail}

%% file: coulomb-riesz-3d-effective-tail.tex
\subsection{An effective ordering from exponent 13/20}\label{sec:effective-all}

We now make the shape and crossing estimates of Section~\ref{sec:stairs} uniform on \(13/20\le g<2/3\). Put \(p=1+g,\ q=2-3g,\ r=p+q,\ \alpha=2-3g/2\). For a real window index \(n\) and an independent phase \(\theta\in[0,1]\) let \(x=n+\theta,\ s=x^{-1},\ t=\log x,\ v=x^{-q}\). With \(A,J\) from the proof of Lemma~\ref{lem:window-interpolation}, write
\[
 U(x,\theta,g)=x^{-p}(J+vA),\quad
 H(n,\theta,g)=U(n+\theta,\theta,g),\quad M(n,g)=\max_\theta H .
\]
At integers \(N\), \(M(N,g)=P_g(C_N-1)\). Derivatives of \(U\) in \(x\) hold \(\theta\) fixed. Derivatives of \(H\) in \(\theta\) hold \(n\) fixed.

\paragraph{Bounds on the differentiated remainder.}
Let \(b=2^g\zeta(-g,\theta)\), \(B=B_g=\max b\), \(D=D_g\), and \(j=-2^g\alpha\zeta(-1-g,\theta)\). The first two terms of \(J\) are \(b+s j\): the coefficient \(\psi'_g(0)=i\alpha\) shifts the phase of the cosine series by \(\pi\) relative to the Hurwitz formula at \(2+g\). Hence \(j_\theta=-p\alpha b\) and \(j_{\theta\theta}=-p\alpha b_\theta\). Define \(R=J-b-sj\) and \(S=A+D\). For \(s\le1\), \(0\le a,k\le2\), and \(13/20\le g\le2/3\),
\begin{equation}\label{eq:effective-rem}
 |\partial_s^a\partial_\theta^k R|\le d_k\frac{s^{2-a}}{(2-a)!},\qquad
 |\partial_s^a S|\le .05\frac{s^{2-a}}{(2-a)!},\qquad
 (d_0,d_1,d_2)=(.04,.25,2.5).
\end{equation}
With one additional \(g\)-derivative the constants for \(R\) at \(k=0,1\) are \(10,100\), respectively, and the constant for \(S\) is \(10\). All finite decimals in the bounds below denote exact rationals.

For details, write \(u=2-2g\). In \(\psi''_g(h)\) each differentiated factor costs at most \(1/|1+ih|\), including the factor \(1/2\) when the second base is differentiated. The remaining power has modulus at most \((1+h^2)^{-g/2}\), and \(|u(u-1)|+2|ug|+|g(g-1)|<1.6\). The second derivative of \((1+h^2)^g\) has modulus at most \(2g+4g(1-g)<3\). Taylor's formula supplies the factor \(z^2s^{2-a}/(2-a)!\) in the rescaled integrals for every \(a\le2\). For \(k\) phase derivatives the integral of \(z^{\sigma-1}\) against the absolutely summed geometric kernel is bounded by
\[
 I(\sigma,k)=\Gamma(\sigma)\zeta(\sigma-k)/(2\pi)^{\sigma-k}.
\]
The majorants are \(2^{1+g}1.6\, I(3+g,k)\) and \(6 I(5-2g,0)\). Even at \(k=2\), the zeta argument exceeds one. For \(g\)-derivatives apply Cauchy's estimate on complex discs of radius \(.02\), using the analytic half-sum with the Schwarz-reflected conjugate in place of the real part. On these discs \(.63\le\Re g\le103/150,\ |\Im g|\le.02\). The phases in the edge powers and prefactor contribute a factor at most \(e^{2\pi(.02)}\). The coefficient estimates, with \(|u|\le.742,\ |u-1|\le.377,\ |g|\le.688,\ |g-1|\le.371\), are bounded by \(2^{1+\Re g}3\) at the edge and \(8\) at the origin, where \(|2\sin(\pi g)|\le2\cosh(.02\pi)\). The corresponding moment bounds with real parts in the arguments, divided by .02, give the asserted constants. These bounds concern the smooth remainders at the periodic seam. Derivatives of \(b\) there are unnecessary.

\paragraph{Scalar enclosures.}
The ancillary tail checker encloses the moments in \eqref{eq:effective-rem}, \(|b|<.31,\ |j|<.052\) globally, and the following coefficients. The plain prime on \(D\) denotes a \(g\)-derivative. The last line of bounds applies to \(\theta\in I=[.35,.39]\).
\begin{gather*}
 .107<B<.112,\quad .145<D<.157,\quad .40<D'<.75,\quad
 \log(rD/(pB))>.29,\\
 b_\theta(.35)>.04,\qquad b_\theta(.39)<-.033,\\
 .101<b<.117,\quad |b_\theta|<.08,\quad -2.8<b_{\theta\theta}<-2.1,\\
 |b_g|<.3,\qquad |b_{\theta g}|<2,\qquad |j|<.025,\qquad |j_g|<1 .
\end{gather*}
For reproducibility, the checker uses 128 closed subintervals of the \(g\)-interval and 32 of \(I\), with 96-bit balls. For \(\zeta(z,\theta)\) it sums two terms, then uses Euler--Maclaurin through the \(B_8\) term at \(w=2+\theta\). With \(k=z+7>0\) and \(a=2\zeta(8)/(2\pi)^8\), the remainder radius is \(a|(z)_8|w^{-k}/k\), by the Fourier bound for the periodic Bernoulli polynomial. Differentiating the integral remainder and bounding its modulus gives the radius
\[
 \frac{aw^{-k}}k\left(|((z)_8)'|+|(z)_8|(\log w+1/k)\right).
\]
The tangent at .37 bounds \(B\) from above because the phase maximiser lies in \(I\). Its lower bound uses \(b(.37)\).

\paragraph{Excluding small indices.}
For \(1\le x\le3\) the checker verifies \(T_g(1/x)<P_g\) by direct interval upper bounds on the first two closed windows. On each \(x\)-box it uses the nonnegative upper endpoint of \(1-(k/x)^2\) to bound the \(k\)th summand and bisects until the inequality is strict. For \(3\le x\le101\), multiplying the excess by \(x^{p+1}\) gives
\[
 x^{p+1}U\le .112x-.145x^{.95}+.052+.045/3 .
\]
Indeed \(q\le.05,\ |R|+v|S|\le .045s^2\). The convex upper bound is negative at both ends and hence throughout. The global maximum is positive by Corollary~\ref{cor:diverge} and the subcritical bound \(L>1\). Thus it suffices to compare \(n\ge100\).

\paragraph{Phase optimisation and radial signs.}
At fixed phase put
\[
 F=x^{p+1}U_x=-pJ-sJ_s+v(-rA-sA_s),\quad G=F_t-(p+1)F,\quad
 Z=J_{\theta\theta}+2sF_\theta+s^2G.
\]
Then \(x^p H_\theta=J_\theta+sF,\ x^p H_{\theta\theta}=Z\). Globally \(s\le.01,\ |F|<.80,\ |J_\theta-b_\theta|<.54s\) by the preceding bounds and \(j_\theta=-p\alpha b\). Since \(b_\theta\) decreases and its two endpoint slopes have magnitudes exceeding .033 on the appropriate sides of \(I\), the maximum is inside \(I\). There \(|-pb+rDv|<.195,\ |F|<.20\), and
\[
 F_t=-qrDv+(p+1)sj+(p+1)sR_s+s^2R_{ss}
       +v\{qrS+(q+r+1)sS_s+s^2S_{ss}\}.
\]
Consequently \(|F_t+qrDv|<.071s,\ |G|<.55\). Also \(|j_\theta|<.201,\ |j_{\theta\theta}|<.14,\ |F_\theta|<.14\), giving \(Z<-2.09\). The maximising phase is unique and smooth in \(n,g\). At stationarity \(|b_\theta|<.41s\), whence \(0\le B-b\le b_\theta^2/(2\cdot2.1)<.041s^2\). Inserting this gain into \(F,F_\theta\) gives
\begin{equation}\label{eq:effective-F}
 |F+pB-rDv|<.07s,\qquad |F_\theta|<1.24s .
\end{equation}
For the first inequality the linear coefficient is at most \((p+1).025\) and the quadratic coefficient is at most \(p(.041)+(1+p/2).04+(1+r/2).05\). For the second the coefficient is bounded by \(p(.41)+(p+1)(.201)+(1+p/2).25s\).

Let \(n_*=(rD/(pB))^{1/q}\), \(y=\log(x/n_*)\). The scale bound yields \(n_*>e^{.29/q}>330\) and \(qn_*\ge.05e^{5.8}\). On \(100\le x\le e^{-.05}n_*\), the leading term of \(xF\) in \eqref{eq:effective-F} is \(pB(n_*^q x^{1-q}-x)\), concave in \(x\). At 100 it is at least \(100pB(e^{.29-.05\log 100}-1)>.07\). At the other endpoint it is at least \(pB e^{-.05}n_*(.05q)>.07\). Thus \(F>0\) there. On \(x\ge e^{.05}n_*\), the negative of this leading term increases and its endpoint value is at least \(pB n_*(.05q)e^{-.05q}>.07\). Hence \(F<0\) there.

\paragraph{Strict curvature and a moving transition.}
In \(|y|\le.1\) put \(W=rDv=pBe^{-qy}\). Here \(s/q<.067,\ .995<e^{-qy}<1.006,\ |e^{-qy}-1|<.101q\). From \eqref{eq:effective-F} and the bound on \(F_t\) one obtains
\[
 |G+qW+(p+1)(W-pB)|<.26s,\qquad G<-.11q,\qquad |G|<.26q .
\]
For the signed estimate use \(1.65(.107)(.995-(8/3)(.101))-.26(.067)>.11\). At the optimal phase, implicit differentiation of \(H_\theta=0\) gives
\[
 x^{p+2}M_{nn}=G-\frac{(F_\theta+sG)^2}{Z}<0,
\]
since the positive correction is at most \(.77s^2<.11q\).

For the mixed derivative write \(F_{g|v}\) for the derivative at fixed \(x,\theta,v\). Its leading terms are \(-b-pb_g+v(-2D+rD')\). The errors are bounded by \(s(|j|+(p+1)|j_g|)\) and \(s^2\{.04/2+(1+p/2)10+.05+(1+r/2)10\}\). Thus \(-1<F_{g|v}<2.3\). Restoring \(v=x^{-q}\) adds \(3tv(-rA-sA_s)\). Since \(W\ge .995pB\), \eqref{eq:effective-rem} and \eqref{eq:effective-F} give \(3v(-rA-sA_s)-F>.51\). Hence \(F_g-tF>.51t-1\) and \(|F_g|<2.3+.82t\). Moreover \(|J_{\theta g}|<2.02\) by \(|j_{\theta g}|<.7\) and \eqref{eq:effective-rem}. At stationarity, where \(J_\theta+sF=0\), the exact mixed derivative is
\[
 x^{p+1}M_{ng}=F_g-tF-
      \frac{(F_\theta+sG)(J_{\theta g}+sF_g)}{Z}>0 .
\]
Indeed the correction has modulus at most \((1.26s/2.09)(2.02+s(2.3+.82t))<.013+.00006t\), and \(t\ge\log100\).

\begin{proof}[Conclusion of Theorem~\ref{thm:all-windows}]
For \(100\le n\le a=e^{-.05}n_*-1\), the envelope derivative \(M_n=x^{-p-1}F\) is positive. For \(n\ge b_0=e^{.05}n_*\) it is negative. For all \(n\in[a-2,b_0+2]\) and \(0\le\theta\le1\), \(|\log((n+\theta)/n_*)|\le .1\) since \(n_*>330\). Hence \(M\) has a single peak \(m\in(a,b_0)\). With \(\Delta(h,g)=M(h+1,g)-M(h,g)\), strict concavity and positive mixed derivative give \(\Delta_h<0,\Delta_g>0\) on \([m-1,m]\) by integration. Its unique zero \(\nu(g)\) lies in \((m-1,m)\), has \(\nu'=-\Delta_g/\Delta_h>0\), and tends to infinity because \(m>a\). The signs on the two remaining rays follow from the one-sided monotonicity of \(M\). The negative excess of the small physical windows excludes them. Thus when \(\nu\notin\mathbb Z\) only \(\lceil\nu\rceil\) wins, and when \(\nu=N\) precisely windows \(N,N+1\) tie with \((C_{N+1}-C_N)'=\Delta_g/P_g>0\).

At \(g=13/20\), Section~\ref{sec:finite-all} gives the unique winner 498. The preceding alternatives force \(497<\nu(13/20)<498\). Hence \(\nu\) passes every integer \(N\ge498\) exactly once on \((13/20,2/3)\), and there is no crossing at the join. Section~\ref{sec:finite-all} supplies the earlier crossings down to the endpoint \(g=.602780\), and Theorem~\ref{thm:main} gives unique window one below that endpoint. This proves the asserted global ordering. Near \(2/3\) its thresholds coincide with those of Theorem~\ref{thm:stairs}, since the winning indices agree there.
\end{proof}